\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,xcolor}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}

\newcommand{\Pp}{\mathcal P}
\newcommand{\eps}{\varepsilon}
\newcommand{\ol}{\overline}
\DeclareMathOperator{\rad}{rad}
\usepackage{fancyhdr}
\definecolor{ink}{HTML}{194F57}
\newtheorem{prop}[theorem]{Proposition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\PP}{\mathbb P}

\allowdisplaybreaks[2]
\newcommand{\Av}{\operatorname{Av}}
\newcommand{\supp}{\operatorname{supp}}

\hypersetup{pdftitle={On the inverse large sieve},bookmarksnumbered=true}
\title{\color{ink}On the inverse large sieve}
\author{Severin Everglaise}
\date{18 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Suppose that $A \subset \{1,\dots, X\}$ and that, for each odd prime $p \le \sqrt{X}$, the set $A$ occupies at most $(p+1)/2$ residue classes modulo $p$. Suppose that $|A| \ge \sqrt{X} (\log X)^{-B}$. Then, with at most $O_B(1)$ exceptions, $A$ is contained in the set of values of a quadratic. This resolves (a corrected form of) Ben Green's Open Problem 47.

A related proof of a similar result may be found at \url{https://tinyurl.com/bdbhsd6c}. The five mathematicians listed there will collaborate on writing a human readable account of the arguments.

\end{abstract}

\tableofcontents
\newpage
\section{Statement and plan}
Put $L=\log X$, $\ell=\log L$, and write $[X]=\{1,\ldots,\lfloor X\rfloor\}$.
All primes in local restrictions are odd. Write $\chi_p$ for the
Legendre symbol with value zero at zero.

\begin{theorem}[Proposed inverse theorem]\label{thm:main}
Fix $B>0$. For all sufficiently large $X$ in terms of $B$, let
$L^{-B}\le c\le 1$ and suppose that
\begin{equation}\label{hyp}
 A\subseteq [X],\qquad |A|\ge c\sqrt X,\qquad
 |A\bmod p|\le (p+1)/2\quad(2<p\le\sqrt X).
\end{equation}
There exist coprime integers $m>0,J$ and a nonzero signed squarefree
integer $D$ coprime to $m$ such that
\begin{equation}\label{main}
 \begin{split}
 \#\{x\in A:mx+J\ne Dn^2\text{ for every }n\in\Z\}&\ll 1/c,\\
 |D|\max(m,|J|/X)&\ll c^{-2}(1+\log\log(3/c))^2 .
 \end{split}
\end{equation}
For fixed $0<\eps<1$, writing $M_p=\max_j|\E_{x\in A}\chi_p(x+j)|$,
we also have
\begin{equation}\label{logbad}
 \sum_{\substack{2<p\le\sqrt X\\M_p\le1-\eps}}\log p
 \ll_\eps \log(2/c).
\end{equation}
The implied constants in \eqref{main} are absolute. Equivalently
the size threshold in terms of $c$ is
\[
 X_0(c)=\max\{X_*(B),\,\exp(c^{-1/B})\}.
\]
We give no numerical value for $X_*(B)$.
\end{theorem}

The covering polynomial is $P(n)=(Dn^2-J)/m$. Theorem~\ref{thm:main}
uses only classical analytic inputs. It gives the bound
$O(\sqrt X/|A|)$ on taking $c=\min(1,|A|/\sqrt X)$, since the
large sieve gives $|A|\ll\sqrt X$ under the residue hypothesis.

\paragraph{Boundedly many exceptions.}
Section~\ref{sec:strip} uses the additional input that every
primitive nonprincipal quadratic Dirichlet $L$-function is
zero-free in $\Re s>7/8$, as stated in \cite{QRH}.
Proposition~\ref{prop:fixedk} there shows that $j$ exceptions,
for fixed $j\ge1$, imply
\[
 c\ll_j(\ell/L)^{j-1+2^{-j}} .
\]
Thus if $j-1+2^{-j}>B$, at most $j-1$ exceptions are possible
for sufficiently large $X$. Taking $j=\lceil B\rceil+1$ gives
at most $\lceil B\rceil$ exceptions for every fixed $B$. In
particular $100$ exceptions suffice at $B=100$, and Proposition~\ref{sharp} shows that this is sharp
for both finite and infinite sets, even for competing quadratics
of unrestricted height. We discuss the precise relation with
\cite[Problem 47]{Problems} in Section~\ref{sec:strip}.

\paragraph{The local target.}
The following weaker information is sufficient. The constant
$\delta$ can be extremely small and can depend on $B$.
\begin{prop}\label{prop:local}
For some $\delta>0$ and all sufficiently large $X$ under \eqref{hyp},
\begin{equation}\label{target}
 \sum_{\substack{L^{0.2}\le\log p\le L^{0.996}\\ M_p<\delta}}
 \frac1p\le 10^{-5}\ell .
\end{equation}
\end{prop}

\paragraph{How the logarithmic loss is paid.}
We use the transfer and permutation method of the work on additive
indecomposability of the primes \cite[Sections 7--9]{OAI}. The proof below
includes the comparisons required here. A sum of products of local
tests is large on $A$. Square it and use Poisson summation. Repeated
Cauchy--Schwarz inequalities then produce a binary tree. At depth $k$
there are $r=2^k$ leaves, each with $m$ freely permutable prime slots.
A permutation preserving the leaves as blocks has probability at most
$\exp(-rm\log r+O(rm))$. We show cancellation for every other
permutation. The cost of the frequency ranges is only
$\exp(O(rm\log k))$. This distinction is the reason that $B$ can be
any fixed constant.

Three features of the implementation matter.
\begin{enumerate}
\item A composite modulus of size $X^{1/2+o(1)}$ has two distinguished
prime factors. A joint Fourier cutoff, following the approach in
\cite{Hybrid,Dec}, permits averaging over an unrestricted integer
after Cauchy--Schwarz.
\item At step $j$ set aside a fresh group of primes. Their transforms
are used just at this step in the comparison. We keep the primes as
factors of the modulus thereafter. Two leaves mixed by a permutation
have a lowest common ancestor, and the group at that ancestor detects
the mixing. 
\item In the signed comparison we use the additive large sieve
to randomize the bulk primes modulo the inactive spectators,
keeping their joint law of sizes and residues at the frequency
factors. For the norm, a divisor weight on each frequency lets
us sum over the tree from the root down.
\end{enumerate}
Sections~\ref{sec:local}--\ref{sec:close} prove
Proposition~\ref{prop:local}. A separate positive moment then
relates the local shifts at different primes and produces a
quadratic containing many points of $A$. We sieve its roots to
control the exceptions and the height. Section~\ref{sec:growing} treats growing
depth and may be omitted for any fixed $B$.

\section{The two distinguished prime factors}\label{sec:local}
Complete $A\bmod p$ to a set $S_p$ of cardinality $(p+1)/2$. Write
$\sigma_p$ for the uniform probability on $S_p$ and $\mu_{p,E}$ for
the empirical measure of any $E\subseteq A$. If
$|E|\gg L^{-B}\sqrt X$, then
\begin{equation}\label{collision}
 \sum_{2<p\le \sqrt X L^{-B-1}}\log p\,
 \|\mu_{p,E}-\sigma_p\|_2^2\ll_B 1+\ell .
\end{equation}
Here the norm uses counting measure. The squared norm is
$\sum_a\mu_{p,E}(a)^2-2/(p+1)$. Count prime divisors of nonzero
differences, bounding their total log weight by $\log X$ per pair.
The equal pairs cost $O(1)$ after normalization. Now use
$\sum_{p\le U}2\log p/(p+1)=2\log U+O(1)$.
A discrepancy $\eta$ against any one test of modulus at most one
costs at least $\eta^2\log p/p$.

Write $e(x)=\exp(2\pi i x)$ and $e_p(x)=e(x/p)$. Put
\[
 f_p(x)=\frac{p1_{S_p}(x)-|S_p|}{p-|S_p|},\qquad
 F_p(t)=p^{-1/2}\sum_{x\bmod p}f_p(x)e_p(-tx).
\]
Then $f_p=1$ on $A$, $F_p(0)=0$, $F_p(-t)=\ol{F_p(t)}$ and
$\E_t|F_p(t)|^2=J_p=(p+1)/(p-1)$. On a squarefree product $q$
use $f_q=\prod_{p\mid q} f_p$, $J(q)=\prod_{p\mid q}J_p$ and
$F_q(t)=\prod_{p\mid q}F_p(t/(q/p))$.
All divisions in residue classes are by units. The coefficient
of $e_q(tn)$ is $q^{-1/2}F_q(t)$.

\paragraph{The large modulus.}
Let $c_0$ be the constant of \cite[Proposition 3.5]{GH} and fix
$0<\gamma<\min(c_0/10,10^{-3})$. A log cell of centre $a$ uses
the prior on primes proportional to $\varphi_0(\log p-a)/p$,
where $\varphi_0$ is a fixed nonnegative smooth function supported
in $[-1,1]$ whose integer translates sum to one. Its normalizer
is $(1+o(1))/a$ by the prime number theorem. For
$G=L/2+o(L)$ take $x=p_1p_2$ by sampling independently
from the two log cells with centres
\[
 G/2-2,\qquad G/2+2 .
\]
Write $U=e^G$ and $\nu$ for the resulting probability on $x$.
The ranges are disjoint, all factors exceed $X^{\gamma/2}$,
$x\asymp U$, and $\nu(x)\ll L^2/U$. Within a transform of modulus
$x$, retain a frequency $t$ if at least one $i=1,2$ has
\[
 \frac{|F_{p_i}(t/(x/p_i))|^2}{p_i}\le X^{-\gamma}.
\]
Call the retained transform $G_x(t)$, with value zero elsewhere,
and its inverse $\widetilde f_x$. It is real and supported in
Fourier space on units. Put $J_G(x)=x^{-1}\sum_t|G_x(t)|^2\le J(x)$.

\begin{lemma}\label{giants}
For some $\rho>0$ the following hold for sufficiently large $X$.
\begin{enumerate}
\item $\E_{x\sim\nu}|\E_{n\in A}(f_x(n)-\widetilde f_x(n))|
\ll X^{-\rho}$.
\item Outside a set of $\nu$-measure $O(X^{-\rho})$, for each
interval $I\subseteq [e^{-5}U,e^5U]$, class $a\bmod M$ and
nonzero rational $b$ with $M$ and the absolute numerator and
denominator at most $X^\rho$,
\begin{equation}\label{mix}
 \frac1U\sum_{\substack{y\in I,\ y\equiv a\bmod M\\(y,x)=1}}
 |G_x(b/y)|^2
 =J_G(x)\frac{|I|}{UM}+O(X^{-\rho}).
\end{equation}
For every $x$ the left side is $O(1)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $N=|A|$. Applying the differenced larger sieve of
Green--Harper \cite[Proposition 3.5]{GH} to the two parity classes
separately deals with the missing restriction at $2$. Indeed,
for a nonempty parity class $S\subseteq A$ take
$K=2|S|^3/E(S)$ in that proposition, where
$E(S)=\|1_S*1_S\|_2^2$ is its additive energy. This gives
$E(S)\ll |S|^2X^{1/2-c_0}$. Combining the two classes by the
triangle inequality in Fourier $L^4$ gives
$E(A)\ll N^2X^{1/2-c_0}$.
For $\widehat\mu(\xi)=\E_{n\in A}e(-n\xi)$ the additive large sieve
applied to $1_A*1_A$ gives
\[
 \sum_{x\asymp U}\sum_{t\bmod x}^*|\widehat\mu(t/x)|^4
 \ll (X+U^2)E(A)/N^4\le U X^{-c_0+o(1)} .
\]
A star means units. For each distinguished factor at most $2X^\gamma$
coordinates exceed the cutoff. Thus at most $U X^{2\gamma+o(1)}$
pairs are discarded, since a discarded frequency must exceed
the cutoff at both primes. Fourier
inversion and Cauchy--Schwarz bound the unweighted sum of absolute
errors over the allowed $x$ by
\[
 \Big(\sum_x J(x)\Big)^{1/2}
 \Big(UX^{2\gamma+o(1)}\sum_{x,t}^*|\widehat\mu(t/x)|^4\Big)^{1/4}.
\]
Here the first sum is over the allowed moduli. The bound on the
prior proves part 1.

For part 2 split the retained set by the first distinguished prime
$p$ passing the cutoff. Each part is a product in CRT coordinates.
Put $\nu_p(u)=|F_p(u)|^2/p$ and
$T_p(z)=\sum_{u\ne0}\nu_p(u)1_{\nu_p(u)\le X^{-\gamma}}e_p(z/u)$.
Parseval gives $\E_z|T_p(z)|^2\le2X^{-\gamma}$. If $x=pD$, the
contribution of this part to the Fourier coefficient of the measure
$|G_x(t)|^2/x$ against $e_x(hb/t)$ is bounded by
$J(D)|T_p(hb/D^2)|$. For each fixed nonzero rational $z$ of height
at most $X^{10\rho}$,
\[
 \sum_p\sum_{\substack{D\asymp U/p\\p\nmid D}} |T_p(z/D^2)|^2
 \ll UX^{-\gamma}\sum_p1/p \ll UX^{-\gamma}.
\]
Indeed $U/p\asymp p$ in both cells. Enlarge the sum on $D$
to a bounded number of complete periods, on each of which the
map $D\mapsto z/D^2$ on units has multiplicity at most two. Take $\rho=\gamma/200$. Markov's
inequality and a union bound over $O(X^{20\rho})$ rationals show
that both relevant $T_p$ are at most $X^{-11\rho}$ except on
a set of $\nu$-measure $O(L^2 X^{42\rho-\gamma})$.

To pass from these Fourier bounds to \eqref{mix}, give each
unit $t\bmod x$ mass $|G_x(t)|^2/x$ and map it to
$M^{-1}(b/t-a)\bmod x$. The map is defined since $M$ and the
numerator and denominator of $b$ are units. Its $h$th Fourier
coefficient differs only by a phase from the coefficient for
$e_x(hb/(Mt))$. For $1\le |h|\le X^{4\rho}$ the rational
$hb/M$ has height at most $X^{10\rho}$, so this coefficient
is $O(X^{-11\rho})$ for nonexceptional $x$. The total mass is
$J_G(x)$. By the Erd\H os--Tur\'an inequality the discrepancy
on intervals of residues is $O(X^{-3\rho})$.

Now write $y=a+Mn$ with $n\in(I-a)/M$. The integers $n$ form
an interval of length $|I|/M+O(1)$ and run through a bounded
number of periods modulo $x$. The mass at $n\bmod x$ is
$|G_x(b/y)|^2/x$ for unit $y$ and zero otherwise. Applying the
discrepancy estimate and multiplying by $x/U\asymp1$ gives
\eqref{mix}. The trivial total mass bound follows by summing a whole period.
\end{proof}

\section{The prime lists and the first moment bound}\label{sec:lists}

Assume Proposition~\ref{prop:local} fails. By taking a sequence
$X\to\infty$ there is a set $\Pp$ of primes in the indicated range
with $\sum_{p\in\Pp}1/p\ge 10^{-6}\ell$ and
\begin{equation}\label{flat}
 \max_{p\in\Pp}\max_j |\E_{z\in S_p}\chi_p(z+j)|=o(1).
\end{equation}
Indeed we may take $M_p=o(1)$ uniformly and discard primes with a
discrepancy greater than $1/\ell$ by \eqref{collision}, at reciprocal
cost $O_B(\ell^3/L^{0.2})$.

Take a large fixed integer $k$ and then let $X$ tend to infinity.
We shall take $k$ sufficiently large in terms of $B$. In Sections
\ref{sec:lists}--\ref{sec:close}, $C$ denotes an absolute constant
which may increase from line to line, independent of $k,B$. A
factor $\exp(o_k(m))$ can absorb any constant depending only on $k$.
Write
\[
 m=2\lfloor k^4\ell/2\rfloor,\quad t=2\lfloor k^2\ell/2\rfloor,
 \quad r_j=2^{j-1},
\]
\[
 \Delta_0=30m\log k,\quad \Delta_j=80 r_jm\log k\quad(1\le j\le k).
\]
At level $l$, $0\le l\le k$, every frequency is a nonzero signed
integer of absolute value at most
\begin{equation}\label{freq}
 V_l=\exp\left(\Delta_0+\sum_{j=1}^l\Delta_j+2^l\sqrt m\right)
 =L^{O_k(1)} .
\end{equation}
All sampled prime values will exceed every $V_l$.

\paragraph{One half of the initial list.}
Each position is sampled independently. We refer to three kinds of
small primes by their roles in the proof.
\begin{itemize}
\item There are $m/2$ \emph{bulk} primes with the common probability
proportional to $1/p$ on $L^{0.997}\le\log p\le L^{0.998}$.
These are the primes we shall permute.
\item Split $\Pp$ into $k$ disjoint sets $\Pp_j$, each of reciprocal
mass at least $10^{-7}\ell/k$. For each $j$ use $t/2$
\emph{spectator} primes, with the common probability proportional
to $1/p$ on $\Pp_j$. The group of type $j$ is used to test
cancellation at step $j$.
\item Use one \emph{compensation} prime for each step $j$, with a log
cell prior as in Section~\ref{sec:local}. These primes make the
sizes balance at the corresponding Cauchy--Schwarz step.
\end{itemize}
There is also one large modulus of law $\nu$. We specify all centres
next. The second half-list is an independent copy.

For the bulk group and for each spectator group in a half-list
multiply the weight by $\varphi_0(S-a)$ where $S$ is the sum
of log primes in that group. Choose a centre $a$ for which the
mean weight is at least $L^{-2}$. Indeed, summing the means over integer
centres gives one, and there are only $O_k(mL^{0.998})$ possible
centres. Write $a_b$ for the
bulk centre and $D_j/2$ for the spectator centres. All these
weights are left unnormalized.

Take $a_b\ge 3L^{0.998}$. Indeed the event that the first four
bulk primes each have logarithm at least $0.9 L^{0.998}$ has
probability $\gg\ell^{-4}$ by Mertens. Pigeonhole on that event
to choose the centre, then use the original independent priors
with no restriction on those four slots. Put $J=2a_b$.
The logarithm of the full bulk product is $J+O(1)$ on the support,
and $6L^{0.998}\le J\ll mL^{0.998}$. In particular
$\sum_i D_i=O_k(mL^{0.996})=o(J)$.

Define $w_j$ in descending order of $j$ by
\begin{equation}\label{targets}
 w_j=J+\sum_{i>j}(w_i+D_i)+\tfrac12\sum_{i<j}D_i-\Delta_j/r_j,
 \qquad
 2G=L+\Delta_0-J-\sum_{i=1}^k(w_i+D_i).
\end{equation}
Use centre $w_j/2$ for the compensation prime of type $j$ and
centre $G$ for the large modulus. For fixed $k$ we have
$w_j=(2^{k-j}+o(1))J$ and $G=L/2+o(L)$. Thus all kinds of primes,
including distinct compensation types, have disjoint ranges,
with the spectator types separated by construction. In the full
list the product $R$ of all entries satisfies
\begin{equation}\label{R}
 \log R=L+\Delta_0+O_k(1)
\end{equation}
on the support of the weights.

\paragraph{Positivity and repeated primes.}
Let $T(n)$ be the expectation for one half-list of the product of the
group weights, $\widetilde f_x(n)$ for the large modulus and
$f_p(n)$ for each small position. Since $f_p=1$ on $A$, independence
and Lemma~\ref{giants} give $\E_A T\ge \frac12 L^{-2(k+1)}$.
Take a real nonnegative Schwartz function $\Psi\ge1_{[0,1]}$ with
$\supp\widehat\Psi\subset[-1,1]$, obtained by squaring a dilate
of a band-limited function. Thus
\begin{equation}\label{positive}
 \frac1{\sqrt X}\sum_{n\in\Z}\Psi(n/X)T(n)^2
 \ge \tfrac14 L^{-B-4(k+1)}\ge e^{-m}
\end{equation}
for $k$ sufficiently large.

If some prime occurs twice in the full list, the product of the
distinct primes is $<X$ by \eqref{R}. Poisson summation reduces the
sum to the complete mean times $\sqrt X\widehat\Psi(0)$. A prime occurring
just once makes this mean zero, including for a factor
of a large modulus, since every retained frequency is a unit.
Consequently both large moduli must coincide, and all other distinct
primes occur at least twice. The complete mean is $O(1)$ by Parseval
at the large modulus and $|f_p|\le 1+O(1/p)$ elsewhere.

Here are details of the loss for such lists. Treat the common large
modulus as one repeated entry. For each ordered full list the prior
is at most
\[
 R^{-1}\ell^{-m-kt}\exp(Cm+O_k(1)).
\]
The factor $(10^7k)^{kt}$, the cell normalizations $L^{O(k)}$
and the absolute constants to the power $m$ fit this bound.
If $Q$ is the product of distinct entries, $R^{-1}\le R^{-1/2}/Q$.
For $b=m+kt+2k+2$ labelled positions the sum of $1/Q$ over all
lists with the required repeats is at most
\[
 \sum_{i\le b}i^b(C\ell)^i/i!\le b^b e^{C\ell}.
\]
Indeed the available entries have reciprocal mass $O(\ell)$,
including $O(1)$ for the large moduli in their fixed multiplicative
interval. With $b=m(1+1/k+o_k(1))$ this bounds the repeated
contribution in \eqref{positive} by
\[
 \exp\{-\Delta_0/2+(4+4/k)m\log k+Cm+o_k(m)\}=o(e^{-m}).
\]

\paragraph{The initial sum.}
A list has two labelled large moduli and a collection of labelled
small prime positions. All its entries must be pairwise coprime.
For product $R$, define the regular transform $\mathcal F_R(s)$
as the product of the local factors at argument $s/(R/a)\bmod a$
over entries $a$. Use $G_a$ for a large modulus, $F_a$ for an
ordinary small prime, and later use the constant $1$ at certain
spectator positions called inactive. Inactive primes still divide
$R$. All positions are active initially. We use the same convention
on a sublist with product $H$, keeping the active or inactive
status of each entry. If $R=PH$ with $(P,H)=1$, this gives
\[
 \mathcal F_R(s)=\mathcal F_P(s/H)\mathcal F_H(s/P).
\]
Division in either factor is taken modulo the corresponding
product. For a list of active small primes alone this notation
agrees with $F_H$ of Section~\ref{sec:local}.
Poisson summation on the distinct lists gives
\begin{align}
 \eta_0&=\E\sum_{0<|s|\le V_0}\mathcal F_R(s) A_0(s),
 &|\eta_0|&\ge e^{-2m},\label{eta0}\\
 A_0(s)&=\sqrt{X/R}\,\widehat\Psi(-sX/R)
     \prod_{\text{groups in both halves}}\varphi_0(S-a).\notag
\end{align}
Here the product in $A_0$ uses the bulk and spectator groups only.
Fourier inversion contributes $R^{-1/2}$ and the normalized
Poisson sum gives $\sqrt X\,\widehat\Psi(-sX/R)$. The zero term
vanishes, and \eqref{R} gives $|s|\le R/X\le V_0$ on the support.
The regular transform is invariant under every permutation of
the bulk values.

\section{One transfer and the resulting tree}\label{sec:transfer}

The purpose of a transfer is to double the number of bulk
positions while retaining just two large moduli. We group terms
according to the residue of a fraction $v/H$ modulo a product $P$,
then square. Equal fractions give the diagonal. For unequal
fractions the key identity is
\[
 \frac{v}{H_+}-\frac{w}{H_-}=\frac{sP}{H_+H_-},
 \qquad s\in\Z\setminus\{0\}.
\]
We will use $s$ as the new frequency and solve for the large
modulus in $P$. The two copies of $H$ will then supply the two
large moduli for the next step. We keep one group of spectators
fixed while squaring, so that each of its primes occurs once
in the new list and supplies a \emph{pair} of Fourier factors.

\subsection*{Lists and coefficients}

For an ordered list $\mathcal L$ with product $R$ we use
\[
 \eta_l=\E_{\mathcal L}\sum_{0<|s|\le V_l}
           \mathcal F_R(s)\,A_l(s;\mathcal L)
 \qquad (0\le l\le k).
\]
The expectation uses the independent original priors at all the
current positions. All restrictions, including pairwise coprimality,
are imposed by setting terms to zero, without renormalizing any
probability. We suppress $\mathcal L$ when the list is clear.
At level zero this is precisely \eqref{eta0}, with the two large
entries in the order of the two half-lists.

We use a convention that will allow us to sum over an unrestricted
integer in place of a large modulus. The coefficient $A_l$ is
defined even when the two large entries are arbitrary positive
integers.
At level zero use the displayed formula for $A_0$ in \eqref{eta0}
with the resulting value of $R$. At higher levels use the recursion
below. Only the outer law $\nu$ requires a large entry to be
a product of primes from the two original cells. No transform $G_x$ is evaluated at a
substituted integer $x$.

A term in the expansion of $A_l$ will be called a \emph{history}.
Its frequencies form a binary tree, with $s$ at the root, and
with two child frequencies for each application of the recursion.
At every node impose the following two conditions.
\begin{enumerate}
 \item The entries of its list are pairwise coprime.
 \item Both large entries are coprime to every frequency in the
 subtree rooted at this node, including the frequency of the node
 itself and those in both branches.
\end{enumerate}
The second condition is automatic for actual samples, since all
their prime factors exceed $V_k$. It specifies the extension to
integer entries term by term. Both conditions apply afresh at
every node, even if a large entry changes position. Small entries
are always sampled primes, hence already coprime to all frequencies.

\paragraph{The split at step $j$.}
Write $r_j=2^{j-1}$. Alongside the two large entries the level
$j-1$ list has the following positions. For each line indexed by
$i$ the count is per type. The last column gives the logarithm of
the product on that line up to $O(r_j)$ on the support of the
cutoffs.
\[
\begin{array}{lcc}
 \text{Positions} & \text{Number} & \text{Logarithm of product}\\ \hline
 \text{Bulk} & r_jm & r_jJ\\
 \text{Compensation, }i\ge j & 2r_j & r_jw_i\\
 \text{Active spectators, }i\ge j & r_jt & r_jD_i\\
 \text{Inactive spectators, }i<j & r_jt/2 & r_jD_i/2
\end{array}
\]
There are no remaining compensation positions of type $i<j$.
For $j=1$ this follows from the two original half-lists, using
$J=2a_b$ and the spectator centres $D_i/2$. We verify the induction
at the end of the step.

Let $\mathbf d$ be the ordered vector of all spectators of type $j$,
and $\mathbf u$ the ordered vector of all compensation primes of
that type. Write $d,u$ for their products. Put $P=xu$, where $x$
is the first large entry. Let $H$ consist of all remaining entries,
including the second large entry. We use $H$ also for its product,
so that $R=dPH$. Expressions such as
$A_{j-1}(v;d,x,\mathbf u,H)$ put the entries back in their
\emph{original labelled positions}. In a list or expectation $d$
always denotes the whole vector $\mathbf d$.

The table gives
\begin{align}
 \log u&=r_jw_j+O(r_j),\qquad
 \log H=T_j+O(kr_j),\label{balance}\\
 T_j&=G+r_j\left(J+\sum_{i>j}(w_i+D_i)
                   +\tfrac12\sum_{i<j}D_i\right)
     =G+r_jw_j+\Delta_j .\notag
\end{align}
Here the large entry in $H$ has logarithm $G+O(1)$, and the last
equality is \eqref{targets}. In particular, whenever $\log x=G+O(1)$
the ratio $H/P$ is $\exp(\Delta_j+O(kr_j))$. This is the reason for
our choice of the compensation primes.

\subsection*{Squaring in a residue class}

Condition on $\mathbf d,x,\mathbf u$, keeping the labels fixed.
For each term let $a=v/H\bmod P$, with $v$ the current frequency.
By the definition of the regular transform,
\[
 \mathcal F_R(v)
  =\mathcal F_P(a/d)\,\mathcal F_H(v/(Pd))\,F_d(v/(PH)).
\]
For instance, at an entry $b$ of $P$ the first factor uses
$(a/d)/(P/b)=v/(R/b)\bmod b$. Here $F_d$ uses every prime of $d$,
since all of them are still active. Put
\begin{align*}
 W(v,H)&=\mathcal F_H(v/(Pd))\,F_d(v/(PH))\,
                A_{j-1}(v;d,x,\mathbf u,H),\\
 B_a&=\E_H\sum_{\substack{0<|v|\le V_{j-1}\\ v\equiv aH\bmod P}}
                  W(v,H).
\end{align*}
In these formulas a term failing a coprimality test is set to zero
before evaluating any inverse. If the fixed entries are incompatible
all $B_a$ and the corresponding outer summand are set to zero.
With this convention
\[
 \eta_{j-1}=\E_{d,x,\mathbf u}\sum_{a\bmod P}\mathcal F_P(a/d)B_a .
\]
On compatible fixed entries with $x$ sampled from $\nu$, the
Chinese remainder theorem gives
\[
 \frac1P\sum_{a\bmod P}|\mathcal F_P(a/d)|^2
     =J_G(x)\prod_{b\mid u,\ b\ {\rm prime}}J_b\le 2 .
\]
Indeed $a/d$ runs over all residues, and in each local factor the
remaining change of argument is multiplication by a unit. The
bound follows from $J_G(x)\le J(x)$ and $J_b=1+O(1/b)$, since
all the primes here exceed $V_k$ and $u$ has $2r_j$ factors.
Jensen's inequality for the outer expectation, followed by
Cauchy--Schwarz in $a$, gives
\[
 |\eta_{j-1}|^2
 \le \E_{d,x,\mathbf u}
       \left|\sum_{a\bmod P}\mathcal F_P(a/d)B_a\right|^2
 \le 2\E_{d,x,\mathbf u}P\sum_{a\bmod P}|B_a|^2 .
\]

The transform of $x$ has disappeared. In $W(v,H)$ the large
entry of $H$ still has its actual law, while $x$ enters only
through products, congruences and the extended coefficient.
Thus $B_a$ is defined for every positive integer $x$. Choose a
nonnegative smooth $\psi$ supported in $[-4,4]$ and equal to one on
$[-3,3]$. Since $|\log x-G|\le 2$ on the support of $\nu$,
we have $2x\nu(x)\le C L^2\psi(\log x-G)$. Applying this inequality
to the nonnegative sum of squares, before expanding it, gives
\begin{equation}\label{step}
 (C L^2)^{-1}|\eta_{j-1}|^2
 \le \E_{d,\mathbf u}\sum_{x\ge1}u\psi(\log x-G)
                 \sum_{a\bmod xu}|B_a|^2
 =\mathcal D_j+\eta_j.
\end{equation}
The factor $u$ comes from $P=xu$. We next identify the two terms on
the right.

\subsection*{The diagonal and the change of variables}

Use independent lists $H_+,H_-$ in the two copies, with frequencies
$v,w$ respectively. Each pair determines at most one residue $a$,
since both products are units modulo $P$. Summation over $a$ therefore
gives exactly
\[
 \sum_{a\bmod P}|B_a|^2
 =\E_{H_+,H_-}
   \sum_{\substack{0<|v|,|w|\le V_{j-1}\\
                   vH_-\equiv wH_+\bmod P}}
      W(v,H_+)\ol{W(w,H_-)} .
\]
The diagonal $\mathcal D_j$ is the contribution to \eqref{step}
with $vH_-=wH_+$ as integers. The fractions $v/H_+$ and $w/H_-$
are reduced, with positive denominators, because the prime factors
of both $H_\pm$ exceed $V_k$. Thus the diagonal requires $v=w$ and
equal products $H_+=H_-$. For fixed $\mathbf d,x,\mathbf u$ its
contribution to the last display is
\[
 \sum_{0<|v|\le V_{j-1}}\sum_{h\ge 1}
       \left|\E_H 1_{\{H=h\}}W(v,H)\right|^2 .
\]
In particular $\mathcal D_j\ge0$. The equality $H=h$ fixes only
the product, so all orderings consistent with it are included.
We count these orderings in Section~\ref{sec:close}.

In every other term the congruence gives a unique nonzero signed
integer $s$ such that
\begin{equation}\label{reverse}
 vH_--wH_+=s x u,\qquad x=\frac{vH_--wH_+}{su}.
\end{equation}
By \eqref{balance} and the support of $\psi$,
\[
 |s|\le V_{j-1}(H_++H_-)/P
      \le 2V_{j-1}\exp(\Delta_j+O(kr_j))\le V_j.
\]
For the last inequality use
$\log(V_j/V_{j-1})=\Delta_j+r_j\sqrt m$ and $k=o(\sqrt m)$.
A prime dividing both $H_+$ and $H_-$ would divide $sP$ and be
coprime to $P$, hence would divide $s$. This is impossible since
the prime exceeds $V_k$. In particular $d,H_+,H_-$ are pairwise
coprime on these terms.

Reducing \eqref{reverse} modulo the two products in turn gives
\[
 \frac{v}{Pd}=\frac{s}{dH_-}\pmod {H_+},\qquad
 \frac{-w}{Pd}=\frac{s}{dH_+}\pmod {H_-}.
\]
The minus sign in the second identity is precisely the sign
introduced by complex conjugation. Thus
\begin{align*}
 \mathcal F_{H_+}(v/(Pd))\,\ol{\mathcal F_{H_-}(w/(Pd))}
 &=\mathcal F_{H_+}(s/(dH_-))\,\mathcal F_{H_-}(s/(dH_+))\\
 &=\mathcal F_{dH_+H_-}(s),
\end{align*}
where we declare the primes of $d$ inactive in the last expression.
They still occur in the denominators of the other arguments.
The two factors $F_d$ from the square will instead occur explicitly
in the new coefficient.

\paragraph{The recursion.}
Order the level $j$ list as $(\mathbf d,H_+,H_-)$ with each block
in inherited order. The large entries are the ones in $H_+$ and
$H_-$, in that order. For fixed $v,w,\mathbf u,H_+,H_-$, replace
the sum over $x$ by the sum over $s$ using \eqref{reverse}.
Conversely a nonzero $s$ gives exactly one value of $x$ if the
quotient in \eqref{reverse} is a positive integer. With the two
child lists admissible, the congruence and the common class $a$
then follow automatically. Hence there is no multiplicity factor
in the change of variables.

We have thus obtained
\[
 \eta_j=\E_{\mathbf d,H_+,H_-}
     \sum_{0<|s|\le V_j}\mathcal F_{dH_+H_-}(s)\,
                  A_j(s;\mathbf d,H_+,H_-)
\]
for the contribution of the unequal fractions. The new list
again has independent original priors. The coefficient is
\begin{equation}\label{rec}
 \begin{split}
 A_j(s)=\sum_{v,w}\E_{\mathbf u}\ &u\psi(\log x-G)
 F_d\big(v/(xuH_+)\big)\ol{F_d\big(w/(xuH_-)\big)}\\
 &{}\cdot A_{j-1}(v;d,x,\mathbf u,H_+)
      \ol{A_{j-1}(w;d,x,\mathbf u,H_-)} .
 \end{split}
\end{equation}
Here $0<|v|,|w|\le V_{j-1}$, and we discard a term if the quotient
test fails or a support condition at any node fails. The new
node's large entries are actual samples in the derivation, so
their coprimality to frequencies in both branches is automatic.
This same formula, with the tests imposed explicitly, defines
$A_j$ when either large entry is later replaced by an integer.

In both children $x$ goes into the first large position and the
large entry of the corresponding $H_\pm$ goes into the second.
The same $\mathbf d$ and $\mathbf u$ return to their old labelled
positions in each child. In particular the expectation over
$\mathbf u$ in \eqref{rec} is taken once for the pair. The internal
samples in the two $A_{j-1}$ factors are independent of each
other and of $\mathbf u$ before the tests. For example, internal
compensation primes drawn on separate branches can coincide if
the node conditions permit it. There is no requirement of
coprimality across the entire tree. This proves \eqref{step}.

\subsection*{Reading the tree}

Each group in $H$ now occurs twice, with its original cutoffs in
the corresponding child. Thus its count and its target logarithm
in the table both double. The type $j$ compensation positions have
been summed out. The type $j$ spectator group occurs once, with
$r_jt=r_{j+1}t/2$ slots and logarithm
$r_jD_j+O(r_j)=r_{j+1}D_j/2+O(r_{j+1})$. Its cutoffs in the
two children constrain the very same slots. This proves the
table by induction, including the logarithmic errors.

Expanding \eqref{rec} downwards from level $l$ gives $2^l$ leaves
with $m$ bulk positions each. Every top bulk position passes to
exactly one leaf. A top spectator of type $i\le l$ passes through
exactly one $H_\pm$ at every split above level $i$. At its unique
level $i$ node it belongs to $\mathbf d$, contributes the pair
of Fourier factors in \eqref{rec}, and is thereafter active in
both children. Below this node all the spectator pairs being
formed have smaller types. Thus there is exactly one pair for
each inactive prime of the top list. In particular there are
$2^{l-i}r_it=2^{l-1}t$ such primes of each type $i\le l$.

\paragraph{Two steps.}
At level two write $M_1,M_2,M_3,M_4$ for the leaf bulk products
in order. The diagram records the bulk product below each node
and the spectators used at its split.
\begin{center}
\begingroup
\setlength{\unitlength}{1pt}
\begin{picture}(406,109)
 \small
 \put(0,97){\makebox(0,0)[l]{Level 2}}
 \put(0,50){\makebox(0,0)[l]{Level 1}}
 \put(0,7){\makebox(0,0)[l]{Leaves}}
 \put(224,102){\makebox(0,0){$M_1M_2M_3M_4$}}
 \put(224,90){\makebox(0,0){\footnotesize\color{ink}$2t$ primes of type 2}}
 \put(140,56){\makebox(0,0){$M_1M_2$}}
 \put(308,56){\makebox(0,0){$M_3M_4$}}
 \put(140,44){\makebox(0,0){\footnotesize\color{ink}$t$ primes of type 1}}
 \put(308,44){\makebox(0,0){\footnotesize\color{ink}$t$ primes of type 1}}
 \put(98,7){\makebox(0,0){$M_1$}}
 \put(182,7){\makebox(0,0){$M_2$}}
 \put(266,7){\makebox(0,0){$M_3$}}
 \put(350,7){\makebox(0,0){$M_4$}}
 \color{ink}
 \put(212,83){\line(-3,-1){60}}
 \put(236,83){\line(3,-1){60}}
 \put(134,37){\line(-3,-2){30}}
 \put(146,37){\line(3,-2){30}}
 \put(302,37){\line(-3,-2){30}}
 \put(314,37){\line(3,-2){30}}
\end{picture}
\endgroup
\end{center}
At a prime $q$ of the left child's group, take $z\in\F_q^\times$
and replace the first two products modulo $q$ by
\[
 (M_1,M_2)\longmapsto(zM_1,z^{-1}M_2).
\]
Both $M_1M_2$ and $M_3M_4$ stay fixed, so \eqref{reverse}
leaves the large entry restored at the root unchanged modulo $q$.
At the left child,
write $v,w,H_\pm$ for the data local to that child. The ratio
$vH_-/(wH_+)$ changes by $z^{-2}$. By \eqref{rec}, $vH_-/(wH_+)$
is the ratio of the Fourier arguments at $q$ whenever they are defined.
For leaves 1 and 3 the same calculation applies at a type 2 prime
at the root. Section~\ref{sec:kernel} uses these changes of
residues under a uniform distribution, keeping the actual sizes
of the primes fixed.

\section{The two comparisons and their arithmetic support}\label{sec:support}

The two histories in a comparison can share many primes, and
the same integer $x$ enters both of them. We first average over
$x$. The Chinese remainder theorem will then leave one factor per
inactive spectator and a separate set of congruences involving
the frequencies. To achieve this separation we must account for
an internal compensation prime that is used more than once.

\subsection*{The two estimates}

Fix $0\le l\le k$ and put $r=2^l$. Call the list at level $l$
the \emph{top list}. Its large entries are $x,y$. The second has
law $\nu$, while for the first we use the measure of bounded mass
\begin{equation}\label{external}
 U^{-1}\psi(\log x-G)\qquad (x\text{ a positive integer}).
\end{equation}
Let $C_s$ be the product of the small primes in the top list and
$D_*$ the product of its inactive spectators. Thus $C_s/D_*$ is
the product of the active small primes. Here the subscript on $C_s$
stands for small and does not indicate dependence on $s$.

We evaluate $A_l(s)$ on two assignments of the same labelled
prime values to the slots of the top list, always with the same
$x,y$ and the same top frequency $s$. Denote the results by
$A_l^{(1)}(s),A_l^{(2)}(s)$. The weight common to the two
assignments contains
\[
 \mathcal W=1_{(x,y)=1}|G_y(s/(x C_s))|^2,\qquad
 \mathcal G=\prod_{a\in\mathcal A}
             |F_a(s/(xy(C_s/a)))|^2 .
\]
We require the top small primes to be distinct and coprime to
$xy$. A term with an undefined inverse is zero. There are two
cases for the assignments and the set $\mathcal A$.
\begin{enumerate}
\item \emph{The final sum.} Here $l=k$. The $rm$ bulk values
can be permuted arbitrarily, while all other slots stay fixed.
Take $\mathcal A$ to be all active small primes, which here are
precisely the bulk primes. Put $K=1$.
\item \emph{The diagonal at step $j=l+1$.} The top list now has
the decomposition $x,\mathbf u,d,H$ of \eqref{balance}, with $y$
the large entry in $H$. Keep $x,\mathbf u,d,y$ fixed, allowing
any permutation of the small primes in $H$ within their types.
Take $\mathcal A$ to consist of the active small primes in $H$
and the primes of $d$. The transform of $xu$ has already been
removed by Cauchy--Schwarz. Put
\begin{equation}\label{arch}
 K=\frac{e^{T_j}}H\frac{u}{e^{r_j w_j}} .
\end{equation}
This factor is $O_k(1)$ on the support of either history, by
\eqref{balance}. It accounts for the variation of $u/H$ around
its nominal value.
\end{enumerate}
In particular $\mathcal A$ contains every bulk prime in both cases.

Call the assignments \emph{matched} if the permutation takes
each whole leaf of bulk values to one whole leaf. Since every
leaf has $m$ bulk slots, an unmatched pair has some second-side
leaf containing two bulk values from different first-side leaves.

\begin{lemma}[Comparison]\label{comparison}
Use \eqref{external} for $x$ and the independent priors on all
other current positions. In both cases,
\begin{align}
 \E\sum_{0<|s|\le V_l}\mathcal W\mathcal G K
 |A_l^{(1)}(s)|^2
 &\le \exp\{r\Delta_0+Crm+o_k(m)\},\label{norm}\\
 \left|\E\sum_{0<|s|\le V_l}\mathcal W\mathcal G K
 A_l^{(1)}(s)\ol{A_l^{(2)}(s)}\right|
 &\ll_{k,N} L^{-N}\quad\text{if unmatched},\label{signed}
\end{align}
where $N$ is any fixed positive number and the $C$ in
\eqref{norm} is independent of $k$. In \eqref{signed} one may
insert a multiplier of modulus at most one depending only on
the current nonbulk values other than $x$.
\end{lemma}

For \eqref{norm} we use the same assignment twice. Even then
the two expansions of \eqref{rec} have independent internal sums.
We carry out a common reduction here. Section~\ref{sec:kernel}
estimates the spectator factors, and Section~\ref{sec:bulk}
justifies the averaging over the bulk primes and completes the
sum over frequencies.

\subsection*{Expanding two histories}

Fix both assignments and all frequencies, including those at the
leaves. In each history there are $2^{l-i}$ nodes of level $i$,
each sampling $2^i$ compensation primes for $1\le i\le l$.
Thus there are exactly $2lr$ internal compensation slots in the
two histories together. Group the terms by the partition of these
slots into classes of equal prime value. Only slots of the same
type in different vectors can be equal. In particular, two
occurrences of the same prime never lie on a single descending
path. There are $O_k(1)$ partitions, or at most $(2lr)^{2lr}$
when $l>0$.

Write $b$ for a distinct internal compensation prime and $n_b$
for the size of its class. Its sampling weight is the product of
the $n_b$ individual priors. In addition, the factors $u$ in
\eqref{rec} give the explicit weight $\prod_b b^{n_b}$.
Each occurrence counted here corresponds to a sampling slot.
The copies of that entry passed down to both children are
already accounted for in the recursion.

At any internal node of level $i$ write $s,v,w$ for the local
parent and child frequencies and $d,u$ for its spectator and
compensation products. In this local notation \eqref{reverse}
takes the form
\begin{equation}\label{split}
 H_\pm=X_\pm C_\pm M_\pm,\qquad
 N_0=vH_--wH_+,\qquad p=N_0/(su).
\end{equation}
Here $X_+,X_-$ are the two current large entries, $M_\pm$
are the bulk products of the two children, and $C_\pm$ are the
remaining small factors in $H_\pm$. In particular $C_\pm$ may
include compensation primes inserted at ancestors. The restored
entry $p$ is an integer on the support and need not be prime.
The two substitutions for the large entries are
\[
 \begin{pmatrix} p\\ X_\pm\end{pmatrix} =
 \begin{pmatrix}
 -w C_+M_+/(su)&v C_-M_-/(su)\\
 e_{\pm,1}&e_{\pm,2}
 \end{pmatrix}
 \begin{pmatrix} X_+\\ X_-\end{pmatrix},
 \qquad e_+=(1,0),\quad e_-=(0,1).
\]
Starting with $(x,y)$, every large entry is therefore a rational
linear form in $x,y$. This same recursion can be evaluated over
the reals or modulo any prime power at which its denominators
are units.

\paragraph{The smooth weight.}
Write $\mathbf P=(P_1,\ldots,P_{rm})$ for the labelled bulk values,
$\boldsymbol\xi=(\log P_a)_{a\le rm}$ and $z=x/U$. Holding $y$
and all nonbulk primes fixed, let $\Omega(z,\boldsymbol\xi)$ be the
product of $K$, the two histories' leaf weights from \eqref{eta0}
and their internal cutoffs $\psi(\log p-G)$, with the prescribed
conjugations. Here \eqref{split} is evaluated over the reals,
leaving all arithmetic tests for later. We set the weight to zero
if an inserted entry is nonpositive. The factor
$\psi(\log z)$ in \eqref{external} stays outside $\Omega$.

On the support of the cutoffs the log of the product at each
of the $2r$ leaves is
$L+\Delta_0+O(k)$ by \eqref{R}. Indeed the two large entries
have logarithm $G+O(1)$ also when they are supplied by the
outer cutoff or an internal cutoff. Each leaf therefore contributes
a factor $\sqrt{X/R}=\exp(-\Delta_0/2+O(k))$. Since
$0\le\varphi_0\le1$ and $K\le \exp(O(kr))$ by \eqref{balance},
the remaining bounded factors give
\begin{equation}\label{smooth}
 |\Omega(z,\boldsymbol\xi)|\le\exp(-r\Delta_0+O(kr))
 \qquad(e^{-4}\le z\le e^4).
\end{equation}

We shall use the bound $L^{O_k(1)}$ for each first derivative
of $\Omega$ in $z,\boldsymbol\xi$ on this interval. To see it, divide every large
entry by $U$ in the matrix formula. On the supports of the group
cutoffs or their derivatives, \eqref{balance} gives
\[
 \log(C_\pm M_\pm/u)=\Delta_i+O(kr_i).
\]
This follows by adding the log constraints on the small entries
alone. Thus the matrix entries and their derivatives in the
$\xi_a$ are $O(V_{i-1}\exp(\Delta_i+O(kr_i)))$, since each bulk
value occurs at most once in a child product. There are at most
$k$ matrices on a path. The normalized large entries on the
cutoffs are bounded away from zero, and
$t\widehat\Psi'(t)$ is bounded. The product and chain rules now
give the derivative bound. The extension by zero causes no
singularity, since the cutoff at a restored entry vanishes on a
neighbourhood of zero in the normalized coordinate.

\subsection*{The support as a set of residue conditions}

Let $F$ be the product of the absolute frequencies at all nodes
of both histories, counting the common top frequency twice, and
put $Q_f=F^2=L^{O_k(1)}$. Starting with $(x,y)=1$ and distinct
top small primes, we claim that the arithmetic support of both
histories can be tested from $x$ modulo
\begin{equation}\label{modulus}
 M_*=Q_f C_s\prod_b b^2.
\end{equation}
Here $Q_f$, the individual primes of $C_s$ and the distinct
$b^2$ are pairwise coprime. Indeed the internal compensation
types are absent from the top list, and every sampled prime
exceeds all frequencies. Here and in Sections~\ref{sec:kernel} and~\ref{sec:bulk},
products indexed by divisors of $C_s$, $C_s/D_*$ or $D_*$ run
over prime divisors.

Require $(x,C_s)=1$ at the outset. The corresponding condition
for $y$ holds by its sampling law. Make the following tests in
each history, from the root down.
\begin{enumerate}
\item At every node, including each leaf, require both large entries
to be units modulo all frequencies in its subtree, including
the frequency of the node itself. At an internal node require
also $s\mid N_0$ in \eqref{split}.
\item For each prime $b\mid u$ at an internal node require
$b\mid N_0$ and $b^2\nmid N_0$.
\item For each prime $q\mid d$ at that node require $p\not\equiv0\bmod q$.
\end{enumerate}

\paragraph{Why these tests suffice.}
Suppose the current entries are pairwise coprime. The first two
tests give $su\mid N_0$, since $u$ is squarefree and $(s,u)=1$.
A prime dividing $H_+$ divides neither $v$ nor $H_-$, so cannot
divide $N_0$. The same argument with $H_+$ and $H_-$ interchanged gives
\[
 (N_0,H_+H_-)=1,\qquad (pu,H_+H_-)=1.
\]
In particular, we need no separate check that the newly sampled
$u$ is coprime to either large entry. The exact divisibilities
in test 2 give $(p,u)=1$. The product $d$ is coprime to $u$ by
type and to $H_+H_-$ by inheritance. Thus test 3 gives the last
coprimality required in the child lists $(d,p,\mathbf u,H_\pm)$.
Induction proves sufficiency, and conversely all tests follow
from the recursion and its support conditions. This argument
uses no factorization hypothesis on the two large entries.
Positivity of the inserted integers is enforced by $\Omega$.

\paragraph{Precision for the three tests.}
For every prime $\lambda\mid F$ we start with
$2v_\lambda(F)$ digits modulo powers of $\lambda$. The only
division costing digits on a path is division by the current
frequency, at cost $v_\lambda(s)$ after testing divisibility.
The total cost along the path is at most $v_\lambda(F)$.
We therefore have enough digits at every node to perform all
parts of test 1. Write $I_f$ for the resulting indicator on the
$x$ coordinate modulo $Q_f$.

At a node sampling $b$, all earlier denominators on its path
are units modulo $b^2$, since earlier compensation types are
different. Test 2 uses the numerator before the division by $b$.
At a spectator $q\mid D_*$, all denominators $su$ are units
modulo $q$. Until the node setting $q$ aside, precisely one
$H_\pm$ on the path contains $q$, so the restored entry is a unit
there. At that node both $H_\pm$ are units. Denote the pair of
$F_q$ factors from \eqref{rec} in history $i$ by $h_{i,q}$,
with the conjugations from its path included, and set it to
zero if test 3 fails. The outer conjugation on the second
history is kept separate. After this split $q$ is active in
both children and all further coprimalities with $q$ follow by
inheritance and the argument above.

These rules also define separate functions of the residue
coordinates when $(x,y)>1$. Their values there will be
immaterial because $\mathcal W$ vanishes. Each test can be
run in its own modulus, with no need to assume success in
another modulus.

\subsection*{Averaging the integer entry}

Fix the small primes and $y$. Write $\mathcal T(x)$ for the
product of the top unit indicator $1_{(x,C_s)=1}$, $\mathcal G$,
$I_f$, the indicators in test 2, and
$\prod_{q\mid D_*}h_{1,q}\ol{h_{2,q}}$. It is a function modulo
$M_*$. By the prime ranges and $|F_a|\le 2\sqrt a$,
\[
 M_*+\prod_b b^{n_b}+\|\mathcal T\|_\infty
 \le \exp\{O_k(mL^{0.998}+L^{0.999})\}=X^{o(1)}.
\]
In \eqref{mix} take the large modulus to be $y$, the rational
to be $s_{\rm top}/C_s$, and the progression modulus to be $M_*$.
Partial summation on each residue class gives, for nonexceptional $y$,
\[
\begin{aligned}
 &\frac1U\sum_{x\ge1}\psi(\log x-G)\mathcal W\,
        \mathcal T(x)\Omega(x/U,\boldsymbol\xi)\\
 &\quad=J_G(y)\left(\int_0^\infty
        \psi(\log z)\Omega(z,\boldsymbol\xi)\,dz\right)
        \E_{\alpha\bmod M_*}\mathcal T(\alpha)
        +O(X^{-\rho+o(1)}).
\end{aligned}
\]
Indeed the smooth function has total variation $L^{O_k(1)}$
on this fixed interval in $z$, and the number of classes is
$X^{o(1)}$. For exceptional $y$ both sides without the error are
$X^{o(1)}$ by the uniform mass bound in Lemma~\ref{giants}.
Their contribution after averaging over $y$ is therefore
$O(X^{-\rho+o(1)})$ as well. This error remains negligible after
restoring $\prod_b b^{n_b}$, averaging over all small primes and
summing over the $L^{O_k(1)}$ frequency choices. We keep $y$
fixed in the resulting main term.

For each active prime $a\mid C_s/D_*$ define
\[
 J_a^*=\begin{cases}
 J_a,&a\in\mathcal A,\\
 1-1/a,&a\notin\mathcal A.
 \end{cases}
\]
On the unit classes modulo $a$ the argument of $F_a$ in
$\mathcal G$, when present, is a fixed unit divided by $x$.
Thus $|F_a|^2$ with the unit restriction averages to $J_a$ over
\emph{all} classes, since $F_a(0)=0$. There is no other test
on this coordinate. Let $\pi_b$ be the probability over
$x\bmod b^2$ that all tests for the prime $b$ hold. The Chinese
remainder theorem gives
\[
\begin{aligned}
 \E_{\alpha\bmod M_*}\mathcal T(\alpha)
 &=\left(\E_{x_f\bmod Q_f} I_f(x_f)\right)
   \prod_{a\mid C_s/D_*}J_a^*\prod_b\pi_b\\
 &\quad{}\times\prod_{q\mid D_*}
 \left(\frac{q-1}{q}\E_{x_q\in\F_q^\times}
        h_{1,q}(x_q)\ol{h_{2,q}(x_q)}\right).
\end{aligned}
\]
In this factorization we have averaged only the residue
coordinates of $x$.
The same labelled bulk primes occur throughout the formula.

\subsection*{The compensation primes}

Fix one internal prime $b$. Its $n_b$ occurrences give congruences
with numerators
\[
 N_{0,j}=\alpha_j x+\beta_j y\pmod {b^2}\qquad (1\le j\le n_b),
\]
where $j$ indexes occurrences in this paragraph. Neither a top
small entry nor a compensation prime inserted higher on the path
can equal $b$. Consequently both entries of the first row of
each ancestor matrix obtained from \eqref{split} are units modulo $b$.
Its second row is a coordinate vector, so the matrix is invertible
modulo $b$. At the node itself the row $(-w C_+M_+,v C_-M_-)$
also has two unit entries. Multiplication by the ancestor matrices
therefore gives a nonzero row $(\alpha_j,\beta_j)$ modulo $b$.

Since $y$ is a unit modulo $b$, if $\alpha_j\equiv0\bmod b$ the $j$th
congruence is impossible. Otherwise its unique solution modulo
$b$ is $x=-\beta_j y/\alpha_j$. Thus all the congruences hold on exactly
one common class modulo $b$ if and only if
\[
 \alpha_j\ne0\quad\text{for all }j,\qquad
 \alpha_j\beta_{j'}-\alpha_{j'}\beta_j=0\quad\text{for all }j,j'
 \qquad\text{in }\F_b .
\]
Write $\theta_b$ for the indicator of these conditions. Of the
$b$ lifts of this class modulo $b^2$, each row forbids exactly
one, since its coefficient of $x$ is a unit. Even if some
forbidden lifts coincide we have
\[
 \pi_b=\frac{\theta_b}{b}(1-\delta_b),\qquad
 0\le\delta_b\le n_b/b .
\]

\paragraph{Weights and absolute errors.}
If $\mu_{b,j}$ is the prior at occurrence $j$ of the class with
value $b$, combining $1/b$ with the explicit weights and priors
gives
\[
 W_b=b^{n_b-1}\prod_{j=1}^{n_b}\mu_{b,j}(b)
     =\mu_{b,1}(b)\prod_{j=2}^{n_b}b\mu_{b,j}(b)
     \le (CL)^{n_b-1}\mu_{b,1}(b).
\]
Here $b\mu_{b,j}(b)\le CL$ follows from the normalizer of a log
cell. We keep the actual weights $W_b$ and distinct values for
different classes. To bound an absolute error, we may sum against
independent representative priors at cost at most
$\exp(Ckr\ell+O_k(1))$, since $\sum_b n_b=2lr$.

For the $ltr/2$ inactive spectators we have the pointwise bound
\begin{equation}\label{sup}
 \prod_{q\mid D_*}|h_{1,q}h_{2,q}|
 \le\prod_{q\mid D_*}16q^2
 \le \exp\{O_k(m L^{0.996})\}.
\end{equation}
The nonbulk active factors have bounded product by $J_a=1+O(1/a)$
and the prime ranges. Since $\log b\ge 2L^{0.998}$, we may replace
all $1-\delta_b$ by one at a cost of at most $2lr\exp(-2L^{0.998})$. Also
\[
 \prod_{i=1}^{rm}J_{P_i}=1+O(rm\exp(-L^{0.997})).
\]
Both errors give $O_{k,N}(L^{-N})$ for any fixed $N$ even after
\eqref{sup}, the preceding domination and the sum over frequencies,
since $mL^{0.996}=o(L^{0.997})$.

\paragraph{Removing the dependence of $\theta_b$ on the bulk primes.}
In a signed sum we must retain the cancellation at the spectator
primes. A restriction on the bulk values coming from $\theta_b$
could interfere with this cancellation. Fix all nonbulk values,
including the internal representatives, and all frequencies.
We can now regard each $\alpha_j$ and each two by two minor above as
a polynomial over $\F_b$ in the \emph{labelled} variables
$P_1,\ldots,P_{rm}$. In particular, a value
occurring in both assignments is represented by a single variable.
All denominators in the ancestor matrices are fixed units. Each
matrix and the final numerator row have degree at most $rm$,
so the degrees of the polynomials are $O(krm)=O_k(m)$.

Define $\theta_b^\circ=1$ if every $\alpha_j$ is a nonzero polynomial
and every minor is identically zero, and set $\theta_b^\circ=0$
otherwise. The indicators $\theta_b^\circ$ and $\theta_b$ can differ only
if some nonzero polynomial on this list vanishes at the sampled
tuple. For a nonzero polynomial of total degree $d$ in
independent variables
whose largest atom is at most $\lambda$, this probability is at
most $d\lambda$. Indeed if the degree in the last variable is
$h$, its leading coefficient has degree at most $d-h$ in the
others. By induction this coefficient vanishes with probability
at most $(d-h)\lambda$, and otherwise the univariate root bound
costs at most $h\lambda$.

All bulk primes are smaller than $b$, so reduction modulo $b$
does not merge any two possible values. Thus we may take
$\lambda\ll\exp(-L^{0.997})$. Under the original independent
priors the probability of any change of an indicator is
$O_k(m\exp(-L^{0.997}))$ by the union bound. Here one drops the
distinctness restriction for this estimate and uses \eqref{smooth}
without conditioning on the support of the cutoffs.
As above, \eqref{sup} and the compensation weights leave an error
$O_{k,N}(L^{-N})$. For the same reason we may now drop distinctness
among bulk primes. The collision probability is
$O((rm)^2\exp(-L^{0.997}))$, and the expressions already obtained
extend to coinciding labels by the same formulas. No assertion
about the original recursion on these tuples is needed.

\subsection*{The remaining average}

To record precisely what must still be averaged, put
\[
 \begin{aligned}
 \mathcal I(\mathbf P\bmod Q_f)&=\E_{x_f\bmod Q_f} I_f(x_f),\\
 \mathcal H_q(\mathbf P\bmod q)&=
       \E_{x_q\in\F_q^\times}h_{1,q}(x_q)\ol{h_{2,q}(x_q)}.
 \end{aligned}
\]
Dependence on the fixed nonbulk data and frequencies is suppressed.
For a given choice of these data the remaining integral is
\begin{equation}\label{separated}
 \int_0^\infty\psi(\log z)\,
 \E_{\mathbf P}\left[
  \Omega(z,\boldsymbol\xi)\,\mathcal I(\mathbf P\bmod Q_f)
   \prod_{q\mid D_*}\mathcal H_q(\mathbf P\bmod q)
 \right]\,dz .
\end{equation}
Here the $P_i$ still have their independent original priors and
$\xi_i=\log P_i$. The factor outside this integral is
\[
 J_G(y)\!
 \prod_{\substack{a\mid C_s/D_*\\ a\ {\rm nonbulk}}}J_a^*
 \prod_{q\mid D_*}(1-1/q)
 \prod_b W_b\theta_b^\circ ,
\]
together with the optional multiplier of \eqref{signed}.
Sum over the distinct class representatives, equality patterns and
frequencies, and average over $y$ and the current nonbulk primes
with their original priors and distinctness restrictions.
This recovers the expression inside the absolute value in
\eqref{signed}, or the left side of \eqref{norm} for identical
assignments, up to a total error $O_{k,N}(L^{-N})$.

Thus, for fixed nonbulk data, the arithmetic factors in
\eqref{separated} see the bulk primes only modulo $D_*Q_f$.
They still share their bulk samples with the smooth factor.
Section~\ref{sec:kernel} first
computes the spectator averages for independent uniform unit
residues. Section~\ref{sec:bulk} passes to this law and estimates
the frequency tests.

\section{The local calculation at a single level}\label{sec:kernel}

We calculate the spectator part of \eqref{separated}. Fix the
unit residues $x_q$ already introduced there, with the factor
$(q-1)/q$ extracted. For now give each labelled bulk slot an
independent uniform unit residue modulo $D_*$, independently of
the real coordinates and the frequency residues. The Chinese
remainder theorem then separates the different $q$. In
Section~\ref{sec:bulk} we justify this replacement for the signed
estimate and use a one-sided comparison for the norm.

\paragraph{The two arguments.}
Fix a spectator $q$ set aside at level $j\le l$ and consider
one assignment. In reversing the tree from the top down, follow
the unique branch containing $q$ until this level. Before reaching
it, exactly one $H_\pm$ at every split on the path contains $q$.
The other is a unit modulo $q$, so \eqref{reverse} makes the
restored large entry a unit there. At the selected node $q\mid d$
and both $H_\pm$ are units. Write
\[
 a=\frac{v}{(d/q)puH_+},\qquad b=\frac{w}{(d/q)puH_-}
 \quad\bmod q ,
 \qquad p=\frac{vH_--wH_+}{su}.
\]
The pair contributes $h=F_q(a)\ol{F_q(b)}$ or its conjugate,
with $h=0$ if $p=0\bmod q$. On the valid points
\begin{equation}\label{arguments}
 a-b=\frac{s}{(d/q)H_+H_-}
    =\sigma\frac{s_{\rm top}}{xy(C_s/q)}=:\alpha,\qquad
 \frac ab=\frac{v H_-}{w H_+}.
\end{equation}
Here $\sigma=(-1)^{n_-}$ with $n_-$ denoting the
number of negative branches from the top to the selected node.
Indeed the regular argument at $q$ in the positive child is the
parent argument and in the negative child it is its negative.
No lower split adds a
test at $q$, since after this reversal $q$ is an active factor in
both child lists and the inherited coprimalities are automatic.

Fix each outside leaf's bulk product separately and the
total bulk product inside the selected node. The two current large entries at the node
are then fixed modulo $q$ since all preceding splits on the path
see only these data. Multiplying the bulk product in the positive
child by $z$ and that in the negative child by $z^{-1}$ preserves
$\alpha$ and multiplies the ratio by $z^{-2}$. With $z$ uniform on
$\F_q^\times$, the ratio is uniform on a coset of the squares.
The single invalid ratio is $1$.

\paragraph{The fourth moment.}
For fixed $\alpha\ne0$ the change of variable
\[
 a=\frac{\alpha\lambda}{\lambda-1},\qquad
 b=\frac{\alpha}{\lambda-1}=a-\alpha
\]
is a bijection from $\lambda\in\F_q^\times\setminus\{1\}$ to
$a\in\F_q\setminus\{0,\alpha\}$. The two excluded values of $a$
give zero since $F_q(0)=0$. The ratio $1$ has contribution zero
and its mass is retained in the normalization. Since
$\chi_q(\lambda)=\chi_q(a)\chi_q(a-\alpha)$, the average of $h$
on a square coset is, up to conjugation,
\begin{equation}\label{local}
 \frac1{q-1}\sum_{a\in\F_q}
 (1\pm\chi_q(a)\chi_q(a-\alpha)) F_q(a)\ol{F_q(a-\alpha)} .
\end{equation}
We denote the sum of the absolute values of its two parts by
$R_q(\alpha)$. The part without characters is $O(1/q)$, since by
orthogonality its numerator is
$\sum_z f_q(z)^2e_q(-\alpha z)$ and $f_q^2=1+O(1/q)$.
For $g=\chi_q F_q$, Gauss summation gives
\[
 |\widehat g(j)|=\left|\E_z f_q(z)\chi_q(z+j)\right|
 =\frac{q+1}{q-1}\left|\E_{z\in S_q}\chi_q(z+j)\right|.
\]
Using normalized additive coefficients, we have
\begin{equation}\label{fourth}
 \E_{\alpha\in\F_q}\left|\E_a g(a)\ol{g(a-\alpha)}\right|^2
 =\sum_j|\widehat g(j)|^4
 \le J_q \max_j|\widehat g(j)|^2=o(1).
\end{equation}
Thus $\E_{\alpha\ne0}R_q(\alpha)^2=o(1)$ uniformly by \eqref{flat},
even if the coset depends on $\alpha$ or other data.

For a single history the ideal second moment of $h$ is $O(1)$,
uniformly in its parameters. Indeed the product of all the bulk
variables is uniform, so $\alpha$ is uniform on the units.
Conditioning on the outside variables and the product in the node
leaves the product in one child uniform, hence the preceding ratio
law applies. The probability of any given valid pair is at most
$2/(q-1)^2$. Now use $\E|F_q|^2=J_q$ twice. This argument works
for fixed nonzero $x,y$ modulo $q$.

\paragraph{Detecting a split of a leaf.}
Suppose the assignments are unmatched. Choose two bulk values
that lie in the same leaf on the second side and in distinct
leaves on the first side. At a spectator prime $q$, multiply
their residues by $z$ and $z^{-1}$, respectively. All second-side
leaf products stay fixed. Exactly two first-side leaf products
change, by reciprocal factors. This transformation preserves the
ideal law. Only the uniform residues are varied, with no change
to the real coordinates or to the residues at other primes.

Take $q$ from the spectator group at the lowest common ancestor of
the two first-side leaves. The first pair $h_1$
is averaged exactly as in \eqref{local}, and the entire second
pair $h_2$ at that same prime is unchanged. This holds even when
the second assignment puts $q$ at a different node. By Cauchy--Schwarz,
\[
 |\E h_1\ol{h_2}|\le
  (\E R_q(\alpha)^2)^{1/2}(\E|h_2|^2)^{1/2}=o(1).
\]
For any other spectator $\E|h_1h_2|\le C$ by the second moment.
The group just used has $r_jt\ge t$ primes. Since there are in
total $lt r/2$ inactive spectators, independence gives the bounds
\begin{equation}\label{localcost}
 \E\prod_{q\mid D_*}|h_{1,q}h_{2,q}|\le C^{ltr/2},
 \qquad
 \left|\E\prod_{q\mid D_*}h_{1,q}\ol{h_{2,q}}\right|
 \le C^{ltr/2}\epsilon_X^{\,t}
 \quad\text{if unmatched},
\end{equation}
where, by \eqref{fourth}, we may take
\[
 \epsilon_X=C\left(\max_{q\in\Pp}\max_j
 |\E_{z\in S_q}\chi_q(z+j)|+\exp(-L^{0.2})\right)=o(1).
\]
The formula includes $l=0$ with the
empty product and no unmatched assignments. For fixed $k$ the
second bound is smaller than $L^{-N}$ for every fixed $N$.
This is the gain from separating the spectator groups by level.

\section{Bulk primes and the frequency sum}\label{sec:bulk}

We finish the proof of Lemma~\ref{comparison}. For the norm a
one-sided bound on the law of a product of primes will suffice.
For the signed estimate we need cancellation, but only at the
inactive spectators. We shall randomize the residues there while
keeping the frequency congruences intact. Both arguments will
also apply when the depth grows in Section~\ref{sec:growing}.

\subsection*{The variables left to average}

Put $D=D_*$, $Q=Q_f$, $M=DQ$ and $n_D=ltr/2$. Thus $(D,Q)=1$
and, on distinct support, $D$ has $n_D$ prime factors. Fix the
frequencies, so that $Q$ is fixed \emph{before} the choice of
the spectators. Write
\[
 Z_0=\exp(L^{0.997}),\qquad Z_1=\exp(L^{0.998}),\qquad
 H_b=\sum_{Z_0\le p\le Z_1}\frac1p\asymp\ell .
\]
In particular $\log M=o(\log Z_0)$. The $rm$ labelled bulk primes
$\mathbf P$ are independent, each with mass $1/(pH_b)$ on this
interval. Repeated values are allowed in the residue formulas, as
justified in Section~\ref{sec:support}.

In \eqref{separated} open the averages over $x_f$ and the $x_q$,
and fix these residues and $z\in[e^{-4},e^4]$, the support
range of the outer cutoff. With $\mathbf P$ as in
Section~\ref{sec:support}, put $W(\log\mathbf P)=
\Omega(z,\boldsymbol\xi)$, $\Theta=I_f(x_f)$ and
$\mathcal H^{(i)}=\prod_{q\mid D}h_{i,q}(x_q)$ for $i=1,2$.
The bulk average now reads
\begin{equation}\label{bulkform}
 \E_{\mathbf P}\,
 W(\log\mathbf P)\,\Theta(\mathbf P\bmod Q)\,
 \mathcal H^{(1)}(\mathbf P\bmod D)\,
 \ol{\mathcal H^{(2)}(\mathbf P\bmod D)} .
\end{equation}
We first fix the spectators and later average the bounds over
their priors. The factors in \eqref{bulkform} have the following
meanings.
\begin{itemize}
\item $W$ is the smooth weight of \eqref{smooth}, including $K$.
Write $A_W,B_W$ for upper bounds on its absolute value and on
the absolute values of its first partial derivatives in the log
coordinates. We may take
\[
 A_W=\exp(-r\Delta_0+O_k(1)),\qquad B_W=L^{O_k(1)} .
\]
\item $0\le\Theta\le1$ records the divisibilities and unit tests
at the frequency factors of both histories. The line conditions
at the compensation primes have already been dealt with.
\item $\mathcal H^{(i)}$ is the product of the
pairs of Section~\ref{sec:kernel}, including the tests at the
restored entries. We restrict to unit $x$ at these primes. By
\eqref{split} each history uses the bulk residues in its tests
and pairs only through the products in its own $r$ leaves.
\end{itemize}
Factors outside \eqref{bulkform} may depend on the spectators.
When estimating absolute errors we use the domination of
Section~\ref{sec:support} and discard bounded factors before
averaging over the independent spectator priors.

\paragraph{One free slot per leaf.}
For $N=D$ or $M$ and any unit class $a\bmod N$, summing over all
integers in the progression gives
\begin{equation}\label{bulkdom}
 \PP(p\equiv a\bmod N)
 \le \frac1{H_b}\left(\frac1{Z_0}
                 +\frac{\log(Z_1/Z_0)}N\right)
 \le \frac{CL}{\varphi(N)} .
\end{equation}
Indeed, separate the first integer and bound the rest by the
integral of $1/u$ divided by $N$. All the bulk primes are units
modulo $M$. In a single assignment, fix all but one slot in
each leaf. Its product is the remaining prime times a fixed unit.
Thus the joint law of the leaf products is bounded by $(CL)^r$
times independent uniform measure on the units. There is only
one factor $CL$ per leaf.

For the signed estimate a slot will have either its original law
or the following modified law. Sample the actual prime, retain
$\log p$ and $p\bmod Q$, and draw an independent uniform unit
modulo $D$ for its last coordinate. Keep different slots
independent. After modifying any subset of the slots, fix
\emph{one} slot to arbitrary admissible coordinates. Since
$m\ge2$, every leaf in either assignment still has a free slot.
For that assignment apply \eqref{bulkdom} modulo $D$, or use
uniformity if the free slot is modified. The single-history
second moment of Section~\ref{sec:kernel}, applied at each $q$,
gives
\[
 \E_{\rm rest}|\mathcal H^{(i)}|^2\le (CL)^r C^{n_D}\qquad(i=1,2).
\]
The free slots can be chosen separately for the two estimates.
Cauchy--Schwarz on the common space of the remaining slots
therefore gives
\begin{equation}\label{onefree}
 \E_{\rm rest}|\mathcal H^{(1)}\mathcal H^{(2)}|\le K_0,
 \qquad K_0=(CL)^r C^{n_D}.
\end{equation}
In particular no independence between assignments is assumed.

\subsection*{Replacing the spectator residues}

First consider just one slot. Partition $[\log Z_0,\log Z_1]$
into at most $\exp(2\ell^2)$ intervals of length at most
$\xi_0=\exp(-\ell^2)$, assigning each endpoint to just one interval.
For one such cell $I$ put $Z=\exp(\inf I)$ and define the
\emph{unnormalized} masses
\[
 w_{p,I}=\frac{1_{\log p\in I}}{pH_b},\qquad
 \lambda_N(a)=\sum_{p\equiv a\bmod N}w_{p,I}\qquad(N=Q,M).
\]
Suppressing $I$ in the notation, define the modified measure
and an auxiliary measure on all residues modulo $M$ by
\[
 \lambda'_M(a)=\frac{1_{(a,D)=1}}{\varphi(D)}
                     \lambda_Q(a\bmod Q),\qquad
 \widetilde\lambda_M(a)=\frac1D\lambda_Q(a\bmod Q).
\]
All three measures have the same mass and the same marginal
modulo $Q$. We need no lower bound for the number of primes
in any individual cell.

Use counting measure for $\ell^1$ norms. The distance from
$\widetilde\lambda_M$ to $\lambda'_M$ is twice the mass that
$\widetilde\lambda_M$ puts on nonunits modulo $D$. This is at
most its distance to $\lambda_M$, since $\lambda_M$ is supported
on units and has the same total mass. Thus Cauchy--Schwarz and
additive Parseval give
\begin{align}
 \|\lambda_M-\lambda'_M\|_1^2
 &\le 4M\sum_{a\bmod M}
       |\lambda_M(a)-\widetilde\lambda_M(a)|^2 \notag\\
 &=4\sum_{\substack{b\bmod M\\ D\nmid b}}
       \left|\sum_p w_{p,I}e(bp/M)\right|^2 .\label{bulkparseval}
\end{align}
Indeed the characters factoring through $Q$ have $D\mid b$,
and precisely their coefficients are retained by the uniform lift.

Average \eqref{bulkparseval} over the independent spectator draws,
with the indicator of distinctness and without conditioning on
that event. A fraction $b/M$ on the right, reduced modulo one,
has denominator $d\le M\le Z^{1/3}$ and
\[
 1<d/(d,Q)\mid D .
\]
For a fixed such fraction, choose any prime factor $q$ of
$d/(d,Q)$. This choice is independent of the draws. The fraction
can occur only if $q$ is a spectator, in which case
$q\ge\exp(L^{0.2})$. By the union bound over $n_D$ slots its
probability of occurrence is at most
\[
 C n_D(k/\ell)\exp(-L^{0.2})\le \exp(-0.9L^{0.2}).
\]
Each fraction occurs at most once for a given $M$. The weights
$w_{p,I}$ do not depend on $D$, so we may now sum over all reduced
fractions. Their spacing is at least $Z^{-2/3}$, and the primes
in the cell lie in $[Z,2Z]$. By the additive large sieve,
\[
 \sum_{d\le Z^{1/3}}\ \sum_{\substack{a\bmod d\\(a,d)=1}}
   \left|\sum_p w_{p,I}e(ap/d)\right|^2
 \ll (Z+Z^{2/3})\sum_p w_{p,I}^2\ll1 ,
\]
using $\sum_p w_{p,I}\le1$ and $\max_p w_{p,I}\ll1/Z$.
Taking square roots after averaging and summing over the cells
now gives
\begin{equation}\label{largesieveextension}
 \E_D 1_{\rm distinct}\sum_I\|\lambda_M-\lambda'_M\|_1
 \le \exp(-0.4L^{0.2}).
\end{equation}
For $D=1$ the two measures agree. These estimates are uniform
in the fixed frequency modulus $Q$ in the stated range.

\paragraph{The signed estimate.}
Change the law of the $rm$ slots in \eqref{bulkform} one at a
time. In one difference, freeze $W$ at the left endpoint of
the cell in the changed coordinate only. Under either law the
error is at most $\xi_0 B_W K_0$, by first fixing this slot and
using \eqref{onefree} on the others. This bound already includes
all cells, since the slot has total mass one and each realization
belongs to a unique cell. With the coordinate frozen,
the average over the remaining slots is a function of the cell
and the residue modulo $M$, bounded in modulus by $A_W K_0$.
Thus for that cell the change costs at most
$A_W K_0\|\lambda_M-\lambda'_M\|_1$. By
\eqref{largesieveextension} the total replacement error, averaged
over the spectators, is at most
\begin{equation}\label{sloterror}
 rm K_0\left(2B_W\exp(-\ell^2)+A_W\exp(-0.4L^{0.2})\right).
\end{equation}
Only the cells in a single coordinate have been summed over.

With all slots modified, condition on the actual primes. Then
$W$ and $\Theta$ are fixed, while the residues modulo $D$ are
independent uniform units. For unmatched assignments the second
bound of \eqref{localcost} gives
\begin{equation}\label{unmatchedmain}
 \left|\E_{\rm modified} W\Theta\mathcal H^{(1)}\ol{\mathcal H^{(2)}}\right|
 \le A_W C^{n_D}\epsilon_X^t .
\end{equation}
For fixed $k$ the number of frequency assignments and equality
patterns, the compensation cost and $K_0$ are all $L^{O_k(1)}$. Since $t\sim k^2\ell$ and
$\epsilon_X=o(1)$, \eqref{sloterror} and \eqref{unmatchedmain}
give \eqref{signed} for every fixed $N$. A bounded multiplier
of the kind in Lemma~\ref{comparison} is harmless throughout.

\subsection*{The norm and the frequency congruences}

For \eqref{norm} the two assignments are identical, although
their internal choices of compensation primes and frequencies
can differ. Take absolute values and replace $W$ by $A_W$. The
remaining integrand is a nonnegative function of the \emph{same}
$r$ leaf products modulo $M$ in both histories. By \eqref{bulkdom}
we may use independent uniform products at cost $(CL)^r$.
The Chinese remainder theorem now separates $D$ and $Q$. The
first bound of \eqref{localcost} costs $C^{n_D}$ at $D$. It
remains to bound the probability of the frequency tests at $Q$
and sum that bound over the frequencies.

\paragraph{Exposing the products.}
Work in $(\Z/Q\Z)^\times$. A node carries the product of all
bulk residues below it. The map from the leaf products to the
root product and the positive child product at each internal node
is a bijection. Indeed, given a parent product $M_0$ and its
positive child product $M_+$, the other child product is
$M_-=M_0/M_+$. This reconstructs the leaves from the root down.
Consequently all the new coordinates are independent and uniform.

Expose the root product, then the splits in any order with parents
preceding children. Use each test only once its inputs have been
exposed. In particular, before the split at a node the two current
large entries in each history are already determined to the
required precision by the preceding splits, by the division
argument of Section~\ref{sec:support}. If a required unit test
on these entries fails we discard the term. Tests on the entry
about to be restored are deferred until after this split.

At a node of level $i$ write $s,v,w$ for the parent and child
frequencies in the first history, and $s',v',w'$ for the
corresponding frequencies in the second. By \eqref{split}, integrality
requires
\[
 vX_-C_-M_-\equiv wX_+C_+M_+\pmod{|s|}.
\]
All factors apart from $v,w$ are units modulo $|s|$. Taking
greatest common divisors with $|s|$ gives
$(v,s)=(w,s)=g$, where $g=(v,w,s)$. Otherwise the event is empty.
Set $a=|s|/g$. Divide by $g$, substitute $M_-=M_0/M_+$, and
obtain
\[
 M_+^2\equiv
 \frac{(v/g)X_-C_-M_0}{(w/g)X_+C_+}\pmod a .
\]
The denominator is a unit and the condition is vacuous for $a=1$.
The other history gives a second congruence for the very same
$M_+^2$, modulo $a'=|s'|/(v',w',s')$. If compatible, the two
conditions specify one unit modulo $n=[a,a']$, where brackets
denote the least common multiple. Since $n\mid Q$, the projection
of $M_+$ onto the units modulo $n$ is uniform. A unit has at most
two square roots modulo each odd prime power and at most four
modulo a power of two. Thus the conditional probability is at most
\begin{equation}\label{splitprob}
 P(n):=\frac{2^{\omega(n)+1}}{\varphi(n)} .
\end{equation}
This numerical bound is independent of the outcomes of all
previous splits. Iterated conditioning therefore bounds the joint
probability by the product of \eqref{splitprob} over internal nodes.

\paragraph{A weighted sum over the parent frequencies.}
We now sum this numerical bound, dropping the equality of the two
root frequencies. The useful weight on a frequency $s$ is the
divisor function $\tau(|s|)$. For fixed nonzero $v,w,v',w'$ and
$V\ge1$ we claim
\begin{align}
 &\sum_{0<|s|,|s'|\le V}
   \tau(|s|)\tau(|s'|)P([a,a'])\notag\\
 &\hspace{12mm}\ll (1+\log V)^{16}
     \tau(|v|)\tau(|w|)\tau(|v'|)\tau(|w'|).
 \label{weightedfreq}
\end{align}
Indeed, for fixed $a$ we have $|s|=ag$ with $g\mid(v,w)$, so
\[
 \sum_{s:\,|s|/(s,v,w)=a}\tau(|s|)
 \le 2\tau(a)\sum_{g\mid(v,w)}\tau(g)
 \le 2\tau(a)\tau(|v|)\tau(|w|).
\]
For the last inequality put $d=(v,w)$ and use
$\sum_{g\mid d}\tau(g)\le\tau(d)^2$. Apply the same bound to $s'$.
Grouping the remaining pairs by their least common multiple uses
the identity
\[
 \sum_{[a,a']=n}\tau(a)\tau(a')=\tau(n)^3 .
\]
Both sides are multiplicative, and for $n=p^e$ the left side is
\[
 \left(\sum_{j=0}^e(j+1)\right)^2
 -\left(\sum_{j=0}^{e-1}(j+1)\right)^2=(e+1)^3 .
\]
It remains to bound
\[
 \sum_{n\le V^2}\tau(n)^3 P(n)
 \le 2\prod_{p\le V^2}
 \left(1+\sum_{e\ge1}\frac{2(e+1)^3}{\varphi(p^e)}\right)
 \ll (1+\log V)^{16},
\]
since each factor is $1+16/p+O(1/p^2)$. This proves
\eqref{weightedfreq}.

Insert the two divisor weights at the root, which can only
increase the sum. Sum over the root frequencies holding the
children fixed, using \eqref{weightedfreq} with $V=V_l$.
The four resulting weights are exactly the two weights required
at each of the next two nodes. Continue from parents to children.
There are $r-1$ internal nodes, and at each of the $2r$ remaining
leaf frequencies we use
$\sum_{0<|v|\le V_0}\tau(|v|)\ll V_0(1+\log V_0)$.
Thus the sum of the joint probability bounds is at most
\begin{equation}\label{totfreq}
 \big(C(1+\log V_l)^{16}\big)^{r-1}
 \big(C V_0(1+\log V_0)\big)^{2r}
 \le \exp\big(2r\Delta_0+O(r\sqrt m+r\log(2+\log V_l))\big).
\end{equation}
For $l=0$ only the leaf estimate is needed. Although $Q$ varied
with the frequencies, the bounds being summed no longer contain
$Q$.

Finally multiply \eqref{totfreq} by $A_W$, the cost $K_0$ of the
residue majorant and the compensation cost
$\exp(Ckr\ell+O_k(1))$, including the bounded number of equality
patterns for fixed $k$. Since $lt\ll m$, $k\ell\ll m$ and
$\log(2+\log V_l)=o_k(m)$, the result is
$\exp(r\Delta_0+Crm+o_k(m))$ with absolute $C$. This proves
\eqref{norm} and completes the proof of Lemma~\ref{comparison}.

\section{Diagonals and the final permutation average}\label{sec:close}

\paragraph{Diagonals.}
Fix $j$ and put $r=r_j$, $l=j-1$. In $\mathcal D_j$, the second
copy of $H$ has the same product as the first. It has the same
large modulus $y$, and its small positions are in bijection with
those of the first copy, within types. Indeed the two large
prime ranges and all the small types are disjoint. Each matching
counts one ordered copy on distinct support. All priors within a
type are identical. In particular, apart from the first copy's
probability measure, the second copy costs exactly its point
probability. It has the form $c_H/H$ where
\begin{equation}\label{densityH}
 c_H\le L^2 C^{O(kr)} L^{O(kr)}
      (C/\ell)^{rm}(Ck/\ell)^{n_s},\qquad
 n_s\le krt .
\end{equation}
Here $n_s$ counts all spectator slots in $H$, active or inactive.
For use in the signed estimate, the factors in $c_H$ from the
bulk positions are constants independent of their values, and
all other factors depend only on nonbulk positions. Each factor
is the prior times its prime, or $\nu(y)y$. Thus
Lemma~\ref{comparison} applies also with the bounded multiplier
$c_H$ divided by the right side of \eqref{densityH}. More explicitly,
the proof of that lemma allowed a bounded function of the current
nonbulk positions throughout. No multiplier here depends on the
external integer $x$.

Passing to \eqref{external} in \eqref{step} extracts $U$. Together
with $u/H$ the result is exactly $e^{-\Delta_j}K$ by
\eqref{balance}. The common regular factors in the square are
precisely $\mathcal W\mathcal G$, since inactive positions have
transform one. Thus, writing $\pi$ for the within-type permutation
of the second copy of $H$ and $\mathrm{id}$ for the first,
\[
 \mathcal D_j=e^{-\Delta_j}\sum_\pi
 \E\sum_{0<|s|\le V_l} c_H\mathcal W\mathcal G K\,
 A_l^{(\mathrm{id})}(s)\ol{A_l^{(\pi)}(s)} .
\]
Here the expectation includes only one copy of $H$, and $x$ has
measure \eqref{external}. For each unmatched bijection use
\eqref{signed}.
Even after multiplying by all the bijections and by
\eqref{densityH} the loss is $L^{O_k(1)}$, since
$(rm)!\ell^{-rm}\le (rm/\ell)^{rm}$ and the analogous estimate
holds for the $n_s$ positions. Their combined contribution is
$O_{k,N}(L^{-N})$ for every fixed $N$.

For matched assignments use Cauchy--Schwarz and \eqref{norm}
on the two sides. There are at most $r!(m!)^r$ possible bulk
matchings, $n_s!$ spectator matchings and $O_k(1)$ remaining ones.
The two relevant bounds are
\begin{align*}
 (m!)^r (C/\ell)^{rm}&\le \exp((4\log k+C)rm),\\
 n_s!(Ck/\ell)^{n_s}&\le \exp(Crm).
\end{align*}
For the latter use $n_s\le krt$, $t\le k^2\ell$ and
$\log r\le k\log 2$, so
$n_s\log(Ck^4r)\le Crm$ for large $X$.
Since the cell factors in \eqref{densityH} cost $\exp(O(kr\ell))$,
we have
\begin{equation}\label{diag}
 \mathcal D_j\le
 \exp\{-\Delta_j+r\Delta_0+(4\log k+C)rm+o_k(m)\}
       +O_{k,N}(L^{-N}).
\end{equation}
Take $k$ large enough and then $N$ large in terms of $k$.
It follows that $\mathcal D_j\le e^{-12r_jm}$ for every $j$.

\paragraph{Propagation.}
From \eqref{eta0} and \eqref{step} it follows inductively that
\[
 -\log|\eta_l|\le 2^l\,2m+(2^l-1)\log(2CL^2)<4\cdot2^l m .
\]
Indeed when $|\eta_{j-1}|\ge e^{-4r_jm}$, \eqref{diag} is at most
half of $(CL^2)^{-1}|\eta_{j-1}|^2$.

\paragraph{The last sum.}
At $l=k$ put $r=2^k$. Permute all $rm$ bulk values uniformly
among their positions. This preserves the priors, the product,
and the full regular transform. We may thus replace $A_k$ by its
permutation average $\Av A_k$. Use Cauchy--Schwarz on the sum
over frequencies and current values, putting the transform of $x$
alone in the first factor. This gives
\[
 |\eta_k|^2\le
 \left(\E\sum_s|G_x(s/(yC_s))|^2\right)
 \left(\E\sum_s |G_y(s/(xC_s))|^2
          |\mathcal F_{C_s}(s/(xy))|^2\,|\Av A_k(s)|^2\right),
\]
on pairwise coprime support. In both sums $0<|s|\le V_k$.
In the first factor enlarge the $y$ law to $CL^2/U$ on its
interval. A bounded number of periods and Parseval give
$O(L^2V_k)$. In the second factor enlarge the $x$ law to
$CL^2$ times \eqref{external} by positivity \emph{before}
opening the square.

The small regular transform squared is exactly $\mathcal G$ in
the final case. Only the bulk positions are active.

Expand the permutation average against its conjugate. Two independent
permutations are matched with probability
\[
 \frac{r!(m!)^r}{(rm)!}
 \le\exp(-rm\log r+rm+O_k(1)).
\]
Apply \eqref{signed} to the other pairs, and \eqref{norm} with
Cauchy--Schwarz to matched ones. We conclude that
\begin{align*}
 |\eta_k|^2
 &\ll L^4 V_k\left\{
 \exp(-rm\log r+r\Delta_0+Crm+o_k(m))+O_{k,N}(L^{-N})
 \right\}.
\end{align*}
Since $\log V_k=\Delta_0+80(r-1)m\log k+o_k(m)$, the exponent of
the first term divided by $rm$ is at most
$-k\log 2+140\log k+C+o_k(1)$. This is less than $-10$ for
sufficiently large fixed $k$. Choosing $N$ last contradicts
the propagated lower bound. This proves Proposition~\ref{prop:local}.

\section{A moment across three prime scales}\label{sec:mom}

We now use \eqref{target}, \eqref{collision} and the original hypotheses.
\begin{prop}[A quadratic containing many points]\label{prop:seed}
For some coprime integers $m>0,J$ and nonzero signed squarefree $D$
with $(D,m)=1$ and $\max(m,|J|/X,|D|)\le \exp(O(L^{0.99}))$ we have
\begin{equation}\label{goal}
 \#\{x\in A: mx+J=D n^2\text{ for some }n\in\Z\}
 \ge \sqrt X \exp(-O(L^{0.99})).
\end{equation}
\end{prop}
The difficulty is to relate the maximizing shifts at different
primes. We form a positive moment from three blocks of primes and
a product of $r$ small weights. After Poisson summation, a high
moment in one prime bounds the frequencies with a large squarefree
part. The saving is exponential in $r$ and must hold even when the
phase depends on that prime. The remaining frequencies lie on a
short list of dilates of the squares. Weyl's inequality then makes
the CRT shift close to a rational with small denominator. Overlapping
tuples force those rationals to coincide.

The letters $P,R,d,H,k,r$ are local to this argument. We choose
$k$ growing with $X$ but $k\log L=o(r)$, so an exponential gain
in $r$ absorbs losses of size $L^{O(k)}$.

\paragraph{Choosing the primes.}
Call an odd prime $p\le\sqrt X$ good if $M_p\ge\delta$. For each good
prime choose a sign $\epsilon_p$ and a shift $j_p$ so that
$g_p(x)=\epsilon_p\chi_p(x+j_p)$ has mean at least $\delta$ on $A$.
Call a dyadic interval $[U,2U)$ good if at least half its primes
are good. By the prime number theorem a bad dyadic interval contributes
at least $1/(5\log U)$ to the left side of \eqref{target} if
its whole log interval lies in the range of \eqref{target}. Thus there is a good
dyadic interval $[R,2R)$ with $L^{1/4}\le\log R\le L^{1/2}$.
Choose $d$ a product of $r$ distinct arbitrary primes with
$L^{0.01}\le\log p\le L^{0.02}$, stopping when
\[
 \log d=\frac{\log R}{L^{0.01}}+O(L^{0.02}).
\]
There are enough by the prime number theorem. In particular
\begin{equation}\label{scalesglobal}
 r\ge \frac{\log R}{2L^{0.03}}\ge \tfrac12 L^{0.22},
 \quad r=o(\log d),\qquad
 d^C=R^{o(1)}\quad(C\text{ fixed}).
\end{equation}

Write $G_U$ for the mean of $g_p$ over the good primes in a good
cell $[U,2U)$. For any fixed subset $A'\subseteq A$ of relative
size bounded below in terms of $\delta$, only $O_{B,\delta}(\ell)$
disjoint good cells in the range of \eqref{target} can have
$\E_{A'}G_U<\delta/2$. Indeed by applying \eqref{collision} twice,
\[
 \sum_p\frac{\log p}p |\E_{A'}g_p-\E_A g_p|^2\ll_{B,\delta}\ell
\]
on the good primes there. Each such cell costs $\gg\delta^2$ by
Cauchy--Schwarz and the prime number theorem.

Take $A_R=\{x\in A:G_R(x)\ge\delta/4\}$ of relative size
$\gg\delta$. We choose two further cells $P,Z$ with log endpoints
in $[L^{0.99},L^{0.995}]$ so all three means are simultaneously
large on many points. Partition the range of log endpoints into
intervals $[v,2v]$ and discard the last incomplete interval.
In some interval the good dyadic cells wholly contained there
cover at least $0.95v$. Otherwise each interval has at least
$0.04v/\log 2$ bad cells, each costing at least $1/(10v)$ in
\eqref{target}. There are $0.005\ell/\log 2+O(1)$ intervals,
giving a contradiction.

Take $k$ the nearest even integer to $\log(XR)/(3v)$, so
$2\le k\ll L^{0.01}$. Let $n_0$ be the nearest integer to
$\log(XR)/(k\log 2)$. For each integer $|i|\le L^{0.1}$ consider
\[
 P=2^a,\qquad Z=2^{n_0+i-a},\qquad
 a\log 2\in[1.1v,1.4v].
\]
The complementary log endpoints lie in $[1.5v,1.95v]$ for large
$X$. At most $0.1v/\log 2+O_{B,\delta}(\ell)$ choices of $a$
are lost by requiring both cells good and $\E_{A_R}G_P\ge\delta/2$.
Thus some fixed $P$ has $\gg L^{0.1}$ admissible values of $Z$.
Pass to $A_{RP}=\{x\in A_R:G_P(x)\ge\delta/4\}$, retaining a
proportion $\gg\delta$. For all but $O_{B,\delta}(\ell)$ of these
$Z$, $\E_{A_{RP}}G_Z\ge\delta/2$. Choose one and restrict again.
All three means are now at least $\delta/4$ on $\gg_\delta |A|$
points. Define
\begin{equation}\label{blockproduct}
 H=P^k Z^kR^2/X=R^3\exp(O(kL^{0.1}))=R^{3+o(1)} .
\end{equation}
In particular $k\log L=o(r)$.

\paragraph{The lower bound.}
Use the nonnegative weight
\[
 W(n)=\prod_{u\mid d,\ u\text{ prime}} W_u(n),\qquad
 W_u(n)=\frac{u}{|S_u|}1_{S_u}(n).
\]
Its mean modulo $d$ is one, its maximum is at most $2^r$,
and on $A$ it equals $(1+o(1))2^r$. With the same majorant
$\Psi$ and the even exponents just chosen,
\begin{equation}\label{moment}
 \sum_{n\in\Z}\Psi(n/X)W(n)G_P(n)^kG_Z(n)^kG_R(n)^2
 \ge \sqrt X\,2^r\exp(-o(r)).
\end{equation}
The cost of $L^{-B}$ and of the fixed bias to the power $2k+2$
is $\exp(o(r))$.

\paragraph{Repeated entries.}
Expand the moment as an average over ordered tuples, drawing the
primes independently with replacement in each block. Write $N_U$
for the number of available primes in the block at $U$, so
$N_U\gg U/L$. Tuples with all multiplicities even contribute in
absolute value at most
\[
 \ll X\,2^r\frac{(k!)^2}{N_P^{k/2}N_Z^{k/2}N_R}
 \le \frac{X\,2^r\exp(o(r))}{\sqrt{XH}},
\]
by pairing the positions. This is negligible by \eqref{scalesglobal}.
For another tuple with a repetition, let $q_0>1$ be the product of
the primes of odd multiplicity and $e_0$ that of the primes of
positive even multiplicity. At a prime of even multiplicity
the factor is an indicator excluding one residue. At odd multiplicity
it is $g_p$. Use Fourier expansion modulo $de_0q_0$ and Poisson
summation. At frequency $h/(de_0q_0)$ the $W$ coefficient is at most
$2^r$ in modulus, the even factors cost at most $(h,e_0)/e_0$ and
the odd ones at most $1/\sqrt{q_0}$, with the zero frequency absent.
Hence the absolute contribution for this tuple is
\[
 \ll \frac{X\,2^r}{e_0\sqrt{q_0}}
 \sum_{1\le h\le de_0q_0/X}(h,e_0)
 \ll d\,2^r \sqrt{q_0}\,2^{2k+2},
\]
by summing over divisors of $e_0$. The probability of any repetition
is $\ll k^2 L/R$ and a repetition implies
$\sqrt{q_0}\le\sqrt{XH}\exp(O(k))/R$. The resulting contribution
divided by $\sqrt X$ is at most
$d\,2^r\exp(o(r))\sqrt H/R^2=o(1)$, since $H=R^{3+o(1)}$.

\paragraph{Poisson summation for distinct entries.}
For a distinct tuple let $q$ be the product of its primes,
$j\bmod q$ the CRT shift with $j\equiv j_p\bmod p$, and
$\chi_q$ the Jacobi symbol. Set
\[
 w(b)=\E_{n\bmod d}W(n)e_d(-bn),\quad
 \xi=\frac{j\ol d\bmod q}{q},\quad
 \Delta=\frac{q}{XH},\quad
 \psi_\Delta(t)=\widehat\Psi(-t/\Delta),
\]
with $\ol d$ the inverse modulo $q$. Since $W\ge0$ and
$\E_{n\bmod d}W(n)=1$ by CRT, we have $|w(b)|\le1$.
The argument $h/q$ of $w$ means $h\ol q\bmod d$.
Fix an absolute $C$ so that
$E=\exp(Ck)$ satisfies $E^{-1}\le\Delta\le E$ for every tuple.
By Poisson summation the sum for the tuple is bounded in absolute
value by $2X/\sqrt q$ times
\begin{equation}\label{poisson}
 \left|\sum_{1\le h\le EHd}\chi_q(h)\, w(h/q)\,
 e(\xi h)\,\psi_\Delta(h/(Hd))\right|.
\end{equation}
Indeed at $h/(dq)$ the $q$ coefficient is a constant of modulus
$q^{-1/2}$ times $\chi_q(h)e(\xi h)$ by the quadratic Gauss sum.
The negative frequencies are conjugate, and the zero frequency is
absent. The dilates have uniformly bounded total variation.

\paragraph{The contribution with large squarefree part.}
Write $h=s a l^2$ uniquely, with $s$ squarefree and prime to $d$,
$a\mid d$, and $l\ge1$. We claim that the mean of the absolute
value of the sum in \eqref{poisson} restricted to $s>d^5$,
with zero assigned to tuples with a repetition, is at most
\begin{equation}\label{largepart}
 \sqrt H\,2^{r/2}\exp(o(r)).
\end{equation}
The gain over the lower bound comes from $2^{1/2}<2$.

Fix all entries except the last prime in the $P$ block, denoted by $p$.
The phase and the smooth cutoff both depend on $p$. We can
reduce them to a finite maximum by one partial summation. Set
$N_*=\lfloor EHd\rfloor$ and choose an integer $a_*$ nearest to
$N_*\xi$. The function
\[
 e((\xi-a_*/N_*)h)\,\psi_\Delta(h/(Hd))
\]
has bounded supremum and total variation on $[1,N_*]$, uniformly
in $\xi,\Delta$. The first factor turns through at most half a
revolution, and the second is a dilate of a fixed smooth function.
Thus it suffices to take the maximum of the sums with phase
$e(a_*h/N_*)$ and sharp cutoff $h\le H_*$ over $a_*\bmod N_*$
and $1\le H_*\le N_*$. We also maximize over the unit classes
$q\bmod 4d$, which determine $\chi_q(a)$ by quadratic reciprocity
and determine the argument of $w$ modulo $d$.

Fix these three parameters independently of $p$. Since $P,Z>N_*$,
the condition $(l,q)=1$ only requires omitting multiples of
either $R$ prime. On each dyadic block $S\le s<2S$ with $s>d^5$,
the sum has the form $\sum_s c_s\chi_p(s)$, where $c_s$ is the
product of the fixed primes' characters at $s$ times
\[
 \sum_{a\mid d}\chi_q(a)
 \sum_{\substack{l\le\sqrt{EHd/(Sa)}\\ (l,p_1p_2)=1}}
 w(sa l^2/q)\,e(a_*s a l^2/N_*)\,
 1_{sa l^2\le H_*}.
\]
Here $p_1,p_2$ are the two $R$ primes. The displayed expression is
defined for all $s$ in the block prime to $d$. Set $c_s=0$ outside
the squarefree support $s>d^5$, $(s,d)=1$ in this block.

\paragraph{Coefficient estimates for arbitrary occupied classes.}
Let $B_u(t)=\sqrt u\,\widehat{(W_u-1)}(t)$ using normalized
coefficients. Thus $B_u(0)=0$, $\E|B_u|^2\le1$ and
$\|\widehat B_u\|_\infty\le u^{-1/2}$ since $|W_u-1|\le1$.
These two different Fourier bounds allow us to handle the exact
indicator weight without a pointwise estimate for $B_u$.

We claim that for $e\le\sqrt{2S}$, $(e,d)=1$,
\begin{equation}\label{csquare}
 \sum_{\substack{S\le s<2S\\ e\mid s}}|c_s|^2
 \le e^{-1}H\,2^r\exp(o(r)).
\end{equation}
Here $e^{-1}$ denotes the reciprocal of the integer $e$.
Drop the bounded outer characters and extend the nonnegative
sum to all multiples $s=ez$ prime to $d$ in the block, without
the squarefree condition. In a term $(a,l)$ put $e_1=(l,d/a)$.
Factor its coefficient $w(sa l^2/q)$ by CRT. The scalar extracted
is $\sqrt{ae_1/d}$ and what remains is a product of
$B_u(\kappa_u z)$ over $u\mid d$ with $u\nmid al$, for units
$\kappa_u$ independent of $z$. Call these primes active.

Expand the square in $(a,l),(a',l')$ and let $b$ be the product
of primes active in exactly one term. Every normalized Fourier
coefficient of the remaining periodic product in $z$, including
$1_{(z,d)=1}$, is bounded by $1/\sqrt b$. At a singly active
prime this is the Fourier bound for $B_u$, which already vanishes
at zero. At a doubly active prime use Cauchy--Schwarz and its
mean square. Other primes cost at most one. The two cutoffs
$eza l^2,eza'(l')^2\le H_*$ only shorten the interval of $z$.
The remaining phase is linear. Geometric summation on the
translated $1/d$ frequency grid thus costs
\[
 O\big((S/e+d\log d)/\sqrt b\big)\ll S/(e\sqrt b)
\]
since $S>d^5/2$ and $e\le\sqrt{2S}$.

For given $a,e_1$ the sum of the extracted scalars over $l$ is
at most $\sqrt{EH/S}/\sqrt{e_1}$, by counting multiples of $e_1$.
Thus each prime has three possible states, active, dividing $a$,
or dividing $e_1$, of respective weights $1,1,u^{-1/2}$. Pairing
the states with the extra factor $u^{-1/2}$ when exactly one
is active gives total local weight $2+4u^{-1/2}+3/u$. Multiplying
and using $E=\exp(o(r))$ proves \eqref{csquare}.

\paragraph{A comparison with independent signs.}
Set $m_0=\lceil L^{0.05}\rceil$ and $z_0=2m_0$. For independent
uniform signs $\varepsilon_u$ indexed by primes put
$\varepsilon_s=\prod_{u\mid s}\varepsilon_u$ for squarefree $s$.
Bonami's inequality gives
\[
 \left\|\sum_s c_s\varepsilon_s\right\|_{2m_0}^2
 \le\sum_s z_0^{\omega(s)}|c_s|^2\le H\,2^r\exp(o(r)).
\]
For the second inequality take the product of the smallest
$\lfloor\omega(s)/2\rfloor$ prime factors of $s$. It is at most
$\sqrt{2S}$, so
$z_0^{\omega(s)}\le z_0\sum_{e\mid s,\ e\le\sqrt{2S}}z_0^{2\omega(e)}$.
Apply \eqref{csquare} and sum over squarefree $e$, at cost
$\le z_0\prod_{p\le2S}(1+z_0^2/p)=\exp(o(r))$ since
$m_0^2\log L=o(r)$.
For completeness, the first inequality follows by iterating
$\|A+\varepsilon B\|_{2m_0}^2
 \le \|A\|_{2m_0}^2+2m_0\|B\|_{2m_0}^2$
for a fresh sign. For fixed complex $A,B$ expand the moment,
bound the even terms by those for $|A|,|B|$, and use
$\binom{2m_0}{2i}\le\binom{m_0}{i}(2m_0)^i$.
Then use the triangle inequality in $L^{m_0}$.

To bound the $2m_0$-th moment on good primes $p$ in the $P$ block,
enlarge the nonnegative sum to all odd integers $n$ there,
using $(s/n)$ in place of $\chi_p(s)$ and losing a factor $O(L)$
in the average. For a product of $2m_0$ indices the complete-period
average on odd integers is exactly reproduced by retaining the sign
at 2, and independently setting each odd prime sign to zero with
probability $1/u$. In fact, for odd $u$, reciprocity expresses
$(u/n)$ as $(n/u)$ times a sign depending on $n\bmod4$. Conditional
on $n\bmod8$ the signs at distinct odd primes are independent with
this deletion law, unaffected by the reciprocity sign. The value
$(2/n)$ is uniform on the two signs. Conditional on the deleted
coordinates the preceding norm bound still holds, since this just
sets some $c_s$ equal to zero. This accounts for the possible zeros
without using positivity of any expanded mixed term.

The period in each such average divides $8$ times the product of
the indices, so the total error from incomplete periods is at most
\[
 P^{-1}\exp(O(m_0\log(EHd)))=P^{-1+o(1)}
\]
by the trivial bounds on the number and size of the coefficients.
Here $m_0\log(EHd)\ll L^{0.55}=o(\log P)$. Taking the maximum over the
three parameters costs at most
\[
 (4dN_*^2)^{1/(2m_0)}=\exp(o(r))
\]
in the moment norm, since $\log(EHd)/m_0\ll rL^{-0.02}$ by
\eqref{scalesglobal}. This permits the parameters
to have their actual dependence on the last prime. The same bound
absorbs $L^{1/(2m_0)}$. Summing over $O(\log(EHd))$ blocks proves
\eqref{largepart}.

\section{Recovering a common centre and square class}\label{sec:seed}
Since $X/\sqrt q\le E^{1/2}\sqrt{X/H}$, the lower bound
\eqref{moment} and estimates above give a mean lower bound
$\sqrt H\,2^r\exp(-o(r))$ for the absolute value in
\eqref{poisson} restricted to $s\le d^5$, still assigning zero to
tuples with a repetition. For each tuple this part is bounded by
\[
 \ll \sum_{s\le d^5}\sum_{a\mid d}\sqrt{EHd/(sa)}
 \ll \sqrt H\, d^5,
\]
since $E=d^{o(1)}$ and $2^r=d^{o(1)}$.
Thus a proportion at least $d^{-10}$ of all tuples have distinct
entries and an absolute contribution at least $\sqrt H$ from this part.

\paragraph{Rational approximation.}
For such a tuple, drop the condition $(l,p_1p_2)=1$ with error $O(\sqrt H\,d^5/R)$ by counting
multiples. All $s$ here are below every tuple prime. Split $l$ into
classes modulo $d$, on each of which $w(sa l^2/q)$ is constant.
The remaining phase is quadratic with leading coefficient $\xi s a d^2$
in the progression variable. Let
\[
 M_0=\left\lceil \sqrt{EHd/(sa)}/d\right\rceil+1.
\]
This dominates the number of terms in the progression, and exceeds
every fixed power of $d$ for large $X$. The sum of these bounds
over all progressions and pairs $s,a$ is $\ll\sqrt H\, d^5$.
The cutoff has bounded total variation. By partial summation, for
some $s,a$ and progression an unweighted quadratic sum of length at
most $M_0$ has absolute value $\ge d^{-12}M_0$.

Write $\|\cdot\|$ for distance to the nearest integer. For a reduced
approximation to the leading coefficient with denominator $b$ and
error at most $b^{-2}$, the elementary quadratic Weyl bound for the
squared sum is
\[
 \ll M_0^2/b+(M_0+b)\log(2b).
\]
Indeed differencing reduces it to
$O(M_0+\sum_{h\le M_0}\min(M_0,\|2h\xi s a d^2\|^{-1}))$.
In blocks of length $\lfloor b/8\rfloor$ the points have spacing
$\gg1/b$ by the approximation, and bounded $b$ is trivial.
Apply Dirichlet's theorem with cutoff $\lfloor M_0^2/d^{40}\rfloor$.
The Weyl bound forces $b\le d^{30}$ and we have
$\|b\xi s a d^2\|\le 2d^{40}/M_0^2$. In particular
\[
 \|m'\xi\|\le d^{60}/H,\qquad 1\le m'=bsa d^2\le d^{40}.
\]
From the definition of $\xi$, multiplying the small representative
of $m'j\ol d\bmod q$ by $d$ gives an integer $J'$ with
\[
 m'j\equiv J'\pmod q,\qquad |J'|\le X d^{70}.
\]

Fix every entry except the last $R$ prime so that a proportion at
least $d^{-10}$ of choices for that prime succeeds. The resulting
fractions $J'/m'$ coincide. Indeed the cross differences are
$O(Xd^{110})$ and divisible by the fixed subproduct of size
$\ge XH/(2ER)$, which is larger. Reduce the common fraction to
$J/m$, with $m>0$. Every denominator used here is less than
every tuple prime. Thus we have a set $\mathcal T$ of
$N\gg d^{-10}R/\log R$ distinct primes for which
\begin{equation}\label{common}
 j_p=J/m\bmod p,\qquad 1\le m\le d^{40},\qquad |J|\le Xd^{70}.
\end{equation}

\paragraph{Averaging over square classes.}
Write $\delta_p=\epsilon_p\chi_p(m)$ on $\mathcal T$.
A proportion $\gg\delta$ of $x\in A$ have
$\sum_{p\in\mathcal T}\delta_p\chi_p(mx+J)\ge \delta N/2$ by averaging.
Delete a possible zero of $mx+J$ and write $mx+J=D n^2$,
where $D$ is signed squarefree. Since $n$ has at most $O(L/\log R)$
prime divisors in the block, every resulting class satisfies
\[
 \sum_{p\in\mathcal T}\delta_p\chi_p(D)\ge \delta N/3.
\]
There is no need to exclude repeated factors in the amplifier.
Set $a_0=\lceil4L/\log R\rceil$ and put
\[
 b_j=\sum_{\substack{(p_1,\ldots,p_{a_0})\in\mathcal T^{a_0}\\
                      p_1\cdots p_{a_0}=j}}
                 \delta_{p_1}\cdots\delta_{p_{a_0}}.
\]
By unique factorization $\sum_j|b_j|^2\le a_0!N^{a_0}$.
The primitive quadratic character $\chi^{(D)}$ of fundamental
discriminant $D$ or $4D$ agrees at odd primes with $\chi_p(D)$.
These characters are distinct for distinct $D$, and
\[
 \left|\sum_j b_j\chi^{(D)}(j)\right|\ge (\delta N/3)^{a_0}.
\]
Their conductors are $\le 4Xd^{71}$. Since $(2R)^{a_0}\ge X^4\gg (4Xd^{71})^2$,
the multiplicative large sieve for primitive characters bounds
the number of these $D$, including $D=1$ separately if needed, by
\[
 1+O\left((9/\delta^2)^{a_0}(2R)^{a_0}a_0!N^{-a_0}\right)
 \le \exp\big(a_0(10\log d+O(\log L))\big)
 \le \exp(O(L^{0.99})).
\]
For the final exponent here,
$a_0\log d\ll L^{0.99}$ by the choice of $d$ and
$a_0\log L\ll L^{3/4}\log L$.
Thus one class has at least $\sqrt X\exp(-O(L^{0.99}))$ points.
For this class $(m,D)=1$ since $(m,J)=1$. Also
$|n|\le( Xd^{71}/|D|)^{1/2}$ on it, whence
$|D|\le\exp(O(L^{0.99}))$ by counting roots. This proves
Proposition~\ref{prop:seed}.

\section{Sieving the roots}\label{sec:burgess}
Let $A_0$ be the part of $A$ on the quadratic of
Proposition~\ref{prop:seed}, and let $\mathcal N$ consist of one
nonnegative root $n$ per point. Write $E_0=|A\setminus A_0|$.
The following inequality is used for both exceptional-set bounds.

\begin{lemma}[Missing root classes]\label{roots}
Suppose $A_0$ is nonempty, $m,|D|=X^{o(1)}$, $(m,JD)=1$, and
$\mathcal N$ misses at least $h_p$ classes modulo each prime in a
set $\mathcal S$ coprime to $m$. Then
\begin{equation}\label{rootbound}
 \sum_{d\le X^{0.24}}^{\flat}
    \prod_{p\mid d}\frac{h_p}{p-h_p}\ll \frac{\sqrt X}{|A_0|},
\end{equation}
where $\flat$ restricts $d$ to squarefree numbers supported on
$\mathcal S$.
\end{lemma}
\begin{proof}
The number $r_m$ of solutions of $Dn^2\equiv J\bmod m$ is at most
$4\cdot 2^{\omega(m)}\ll\sqrt m$, by counting roots at each prime
power. On the most populated progression $n=a+mu$ the set
$\mathcal U$ of values of $u$ has size at least $|A_0|/r_m$. It
lies in an interval of length $H_1\le\sqrt{X/(m|D|)}$, since the
nonnegative roots have span at most $\sqrt{mX/|D|}$. At least $h_p$ classes
are still missing for $u$, since $u\mapsto a+mu$ is a bijection
modulo each of the primes under consideration.

For each prime choose $h_p$ missing classes and let $f_p$ equal
$1$ off them and have mean zero, taking a common value on them.
Omit primes with $h_p=0$. The mean square of $f_p$ is $(p-h_p)/h_p$.
For squarefree $d$ supported on the remaining primes, the product
$\prod_{p\mid d}f_p$ equals $1$ on $\mathcal U$ and has only primitive
Fourier frequencies. By Cauchy--Schwarz and Parseval,
\[
 \prod_{p\mid d}\frac{h_p}{p-h_p}
 \le\sum_{a\bmod d}^{*}|\E_{u\in\mathcal U} e_d(au)|^2 .
\]
The additive large sieve bounds the sum over $d\le X^{0.24}$
by $O((1+H_1+X^{0.48})r_m/|A_0|)$, giving \eqref{rootbound}.
For reference the prime terms alone, applied to any set
$\mathcal U$ in an interval of length $H_1$, give
\begin{equation}\label{miss}
 \sum_{p\le Q}\frac{h_p}{p}\le \sum_{p\le Q}\frac{h_p}{p-h_p}
 \ll \frac{1+H_1+Q^2}{|\mathcal U|}.
\end{equation}
\end{proof}

\paragraph{What one exception costs.}
For distinct $x_1,\dots,x_j\in A\setminus A_0$ put
$B_i=D(mx_i+J)$. Each $B_i$ is nonzero and nonsquare, since
$B_i=v^2$ implies $D\mid v$ by squarefreeness and gives a root
$v/D$. Exclude primes dividing
\begin{equation}\label{excluded}
 2mD\prod_i B_i\prod_{i<i'}(x_i-x_{i'}).
\end{equation}
At every other prime $p\le\sqrt X$ the
$s_p=\#\{i:\chi_p(B_i)=-1\}$ corresponding residues are distinct
and lie outside the image of $n\mapsto(Dn^2-J)/m$. This image has
size $(p+1)/2$, so \eqref{hyp} forces at least $s_p$ image residues
to be absent from $A_0$. Every fibre has size two except one of
size one. We may therefore take
\begin{equation}\label{rootloss}
 h_p=2s_p-1_{s_p>0}\ge s_p .
\end{equation}

\begin{lemma}[Negative primes from Burgess's bound]\label{negative}
There is an absolute $\beta>0$ such that, for a nonzero signed
squarefree $b\ne1$, $|b|\le X^{1+o(1)}$, we have
\[
 \sum_{\substack{X^\beta<p\le X^{0.24}\\\chi_p(b)=-1}}\frac1p
 \ge 0.05
\]
for sufficiently large $X$. The assertion is uniform whenever the
$o(1)$ in the exponent is bounded by a fixed function tending to zero.
\end{lemma}
\begin{proof}
Let $\chi$ be the primitive quadratic character of fundamental
discriminant $b$ or $4b$, $q$ its conductor. Set $N=X^{0.35}$,
$z=X^\beta$, $V=\prod_{p\le z}(1-1/p)$ and call an integer rough if
it has no prime factor $\le z$. We use the dimension-one fundamental
lemma of the sieve in the following form. With local densities $1/p$,
mass $M_1$ and level $D_1\ge z^{s_0}$, the sifted mass for nonnegative
weights is between $(1\pm0.01)M_1 V$, up to the sum of absolute
remainders for squarefree divisors up to $D_1$, for $s_0$ a sufficiently
large absolute constant. This follows from the upper and lower
linear sieve weights, whose coefficients have modulus at most 1.

Apply the lower bound to $1-\chi(n)$ for $n\le N$ with level
$X^{0.005}$, taking $\beta$ sufficiently small. On multiples of
$d$ the main term is $N/d$. By the Burgess bound with parameter
3 for primitive characters \cite[(1)]{HB}, the error is
\[
 \ll 1+(N/d)^{2/3}q^{1/9+0.001}\ll (N/d)X^{-0.001}
 \qquad(d\le X^{0.005}).
\]
For lengths exceeding $q$ use complete periods first.
Here $N/d\ge X^{0.345}$, leaving a fixed margin. The sum of
remainders is $o(NV)$. At most $O(N\log q/z)$ rough integers have
$\chi(n)=0$. Thus at least $0.48NV$ rough integers have $\chi(n)=-1$.

Fix $s\ge 2s_0+2$ and take $\beta$ small in terms of $s$.
For $p\le N/z^s$, $p>z$, the number of rough multiples is at most
$1.02NV/p$, by the upper sieve on the cofactor with level
$(N/p)^{1/2}$ and unit counting errors. For $p>N/z^s$ bound their
total number by
\[
 \sum_{\substack{a\le z^s\\a\ {\rm rough}}}\pi(N/a)
 \ll \frac{N}{L}\prod_{z<p\le z^s}(1-1/p)^{-1}
 \ll s\beta NV.
\]
We can take this to be at most $0.01NV$ and $N/z^s>X^{0.24}$.
Since $1.02\log(0.35/0.24)<0.39$, Mertens bounds the contribution
from $X^{0.24}<p\le N/z^s$ by $0.39NV$ for large $X$.
Every remaining negative rough integer has a negative prime factor
in the required range. The same upper bound $1.02NV/p$ proves the lemma.
\end{proof}

\paragraph{The classical bound.}
If $E_0>0$ choose $j=\min(E_0,\lfloor X^{\beta/4}\rfloor)$ exceptions.
We have $|B_i|\le X^{1+o(1)}$. In the interval of Lemma~\ref{negative}
the primes dividing \eqref{excluded} cost $O((j+1)^2L X^{-\beta})=o(1)$
in reciprocal sum. Apply that lemma to the signed squarefree part
of each $B_i$. By \eqref{rootloss} and just the prime terms of
\eqref{rootbound},
\begin{equation}\label{negativecost}
 0.04j\le \sum_p s_p/p\le \sum_p h_p/p\ll\sqrt X/|A_0|.
\end{equation}
The sums here run over the remaining primes in the interval.
Proposition~\ref{prop:seed} makes the right side $X^{o(1)}$, ruling
out $j=\lfloor X^{\beta/4}\rfloor$. Thus $j=E_0=X^{o(1)}$,
so $|A_0|\ge c\sqrt X/2$. Substitution into the very same inequality
gives $E_0\ll 1/c$.

\section{Height and exceptional primes}\label{sec:shape}
Put $\mathcal H=|D|\max(m,|J|/X)$. We prove the following more
precise versions of the remaining estimates in Theorem~\ref{thm:main}.
Along any sequence in its range with $c\to0$,
\begin{align}
 c\sqrt{\mathcal H}&\le
 \left(\frac{16e^{\gamma_{\!E}}}{\pi^2}+o(1)\right)\log\log(1/c),
 \label{constantheight}\\
 \sum_{\substack{2<p\le\sqrt X\\M_p\le1-\eps}}\log p
 &\le\big(\max(2,1/\eps)+o_\eps(1)\big)\log(1/c).
 \label{constantbad}
\end{align}
Here $\gamma_{\!E}$ is Euler's constant. 

\paragraph{Height.}
Write $m=2^\nu m_1$ with $m_1$ odd. The interval of permissible
nonnegative real roots has length $H_2\le m\sqrt{X/\mathcal H}$.
For $|J|\le mX$ this is the bound used above. Otherwise the two
extreme nonnegative squared roots differ by $mX/|D|$ on extending
to $0\le x\le X$, and the larger root is at least $\sqrt{|J|/|D|}$.
Divide the difference by the sum of the roots.

For each of the $r_m$ possible classes $a$, write
\[
 x=Dmu^2+2Dau+(Da^2-J)/m,\qquad n=a+mu.
\]
At every $p\mid m_1$ this is affine with unit slope modulo $p$.
Consequently $u$ can use at most $(p+1)/2$ classes there. Counting
over complete periods modulo $\rad(m_1)$ and a last partial period
gives
\begin{align}
 |A_0|&\le r_m\left(\frac{H_2}{m}
   \prod_{p\mid m_1}\frac{p+1}{2p}+\rad(m_1)\right)\notag\\
 &\le \sqrt{\frac X{\mathcal H}}\,r_{2^\nu}
     \prod_{p\mid m_1}(1+1/p)+X^{o(1)}.
 \label{heightcount}
\end{align}
Here $r_{2^\nu}$ denotes the 2-part of the root count, at most
$1,1,2,4$ for $\nu=0,1,2,\ge3$ respectively.

The odd-prime product is $\ll 1+\log\log(3m)$, and as $m\to\infty$
it is at most
\[
 \left(\frac{4e^{\gamma_{\!E}}}{\pi^2}+o(1)\right)\log\log m.
\]
Indeed use the smallest odd primes first at fixed number of prime
divisors. Their product is at most $m$, so their largest is
$O(\log(3m))$ by the prime number theorem. Mertens gives the
constant $e^{\gamma_{\!E}}/(\zeta(2)(1+1/2))$.
Since $\mathcal H=X^{o(1)}$, multiplying the counting errors and
the exceptional bound by $\sqrt{\mathcal H/X}$ gives $X^{-1/2+o(1)}$.
We obtain $c\sqrt{\mathcal H}\ll 1+\log\log(3\mathcal H)$,
first giving $\mathcal H\ll c^{-4}$ and then the claimed height
bound by substitution. Thus $\log\log m\le\log\log(1/c)+O(1)$
for $m\ge3$ as $c\to0$. This proves \eqref{constantheight}.

\paragraph{Primes without a large coefficient.}
The primes dividing $m$ cost at most $\log m$. For an odd $p\mid D$
all points of $A_0$ have the same residue, so a suitable shift gives
$M_p\ge1-2|A\setminus A_0|/|A|$. For $p\nmid mD$ the shift $J/m$
gives the constant sign $\chi_p(D/m)$ on $A_0$ except for the zeros
$p\mid n$. Hence for large $X$ every remaining bad prime forces
\begin{equation}\label{frequency}
 \PP_{n\in\mathcal N}(p\mid n)\ge\eps-O(1/(c^2\sqrt X)).
\end{equation}
Discard a possible zero root, writing
$\mathcal N^+=\mathcal N\setminus\{0\}$. This changes the lower
bound in \eqref{frequency} by at most $1/|\mathcal N^+|$.
Let $Z$ be the product of all the remaining bad primes and put
$\theta=1-L^{-1/2}$. The small loss in the exponent allows us
to treat the full product at once. Every $n\in\mathcal N^+$ is
at most $Y=\sqrt{2X\mathcal H}$, and the height bound gives
$\log\mathcal H=o(\sqrt L)$. Hence
$Y^\theta\ll\sqrt{X/\mathcal H}$. For each $d\mid Z$ with
$d\le Y$ we have $(d,m)=1$, so the Chinese remainder theorem gives
\[
 d^\theta\#\{n\in\mathcal N^+:d\mid n\}
 \le r_m d^\theta(1+H_2/(md))
 \ll r_m\sqrt{X/\mathcal H}.
\]
Larger divisors contribute nothing. Using
$\gcd(n,Z)^\theta\le\sum_{d\mid(n,Z)}d^\theta$ and Jensen's
inequality we obtain
\[
 \theta(\eps-o(1))\log Z
 \le \log\E_{n\in\mathcal N^+}\gcd(n,Z)^\theta
 \le \log\frac{C r_m\,2^{\omega(Z)}}{c\sqrt{\mathcal H}} .
\]
Since $r_m\ll\sqrt{\mathcal H}$ and $\omega(Z)=o(\log Z)$ as
$Z\to\infty$, this gives $\log Z\ll_\eps\log(2/c)$. Together
with the height bound this proves \eqref{logbad}, completing the
proof of Theorem~\ref{thm:main}.

For the leading constant let $a=\log(1/c)\to\infty$. Then
$\omega(Z)+\log r_m=o_\eps(a)$ since $\log(mZ)=O_\eps(a)$.
Keeping the height in the last display gives
\[
 \tfrac12\log m+\eps\log Z\le a+o_\eps(a).
\]
Bounding $\log m+\log Z$ by the corresponding linear inequality
proves \eqref{constantbad}.

\section{How many exceptions are possible?}\label{sec:strip}

Here we use $L(s,\chi)\ne0$ for $\Re s>7/8$ and every primitive
nonprincipal quadratic character $\chi$ as a separate input, as
stated in \cite{QRH}. No part of Theorem~\ref{thm:main} uses this
input.
Put $\Delta=\log L/L$.

\begin{prop}\label{prop:fixedk}
Suppose \eqref{hyp} holds with $c\ge X^{-o(1)}$, and at least
$c\sqrt X/2$ points satisfy $mx+J=Dn^2$ with $n\in\Z$, $m>0$,
$D$ nonzero signed squarefree, $(m,JD)=1$,
$m,|D|=X^{o(1)}$ and $|J|\le X^{1+o(1)}$. With the zero-free
input above, if $k\ge1$ is fixed and at least $k$ points of $A$
fail this equation, then
\begin{equation}\label{kbound}
 c\ll_k \Delta^{\,k-1+2^{-k}}.
\end{equation}
In particular, at $c\ge L^{-100}$ there are at most $100$ exceptions
for sufficiently large $X$.
\end{prop}

\begin{proof}
Use \eqref{rootloss} for $k$ exceptions $x_i$ with $b_i=D(mx_i+J)$.
Take $L^{100}<p\le X^{1/(100k)}$ excluding the divisors of
\eqref{excluded}, whose reciprocal sum is $o_k(1)$.

For any nonsquare product $b$ of a subset of the $b_i$,
the corresponding primitive quadratic character $\chi$ has
conductor $q\le X^{O_k(1)}$. The zero-free half-plane gives
\[
 \sum_{n\le t}\Lambda(n)\chi(n)\ll t^{15/16}\log^2(qt)
 \qquad(t\ge2).
\]
Indeed on $15/16\le\Re s\le 2$ the logarithmic derivative is
$O(\log(q(|\Im s|+2)))$ by Borel--Carath\'eodory and Cauchy's
estimate for $\log L(s,\chi)$ on nested discs centred at
$2+i\Im s$ of radii between $17/16$ and $9/8$, using polynomial
growth and the Euler product at the centre. Shift truncated
Perron at height $t$ to $15/16$, taking $t$ half-integral so
the truncation error is $O(\log^2 t)$. Removing prime powers
and applying partial summation gives $\sum_p\chi_p(b)/p=o_k(1)$
on our primes. For a square the sum is
$\log(1/\Delta)+O_k(1)$ by Mertens. Since
\[
 h_p=k-1-\sum_{i=1}^k\chi_p(b_i)+2^{-k}\prod_{i=1}^k(1+\chi_p(b_i)),
\]
the linear character sums are negligible and each square product
in the expansion contributes a nonnegative main term. Keeping just
the empty subset gives
\[
 \sum_p h_p/p\ \ge\ (k-1+2^{-k})\log(1/\Delta)-O_k(1).
\]

Apply Lemma~\ref{roots} with these $h_p$. Without the cutoff
on $d$ the sum in \eqref{rootbound} is
$\prod_p(1-h_p/p)^{-1}\gg_k \Delta^{-(k-1+2^{-k})}$.
Under the normalized product weights the primes occur independently
with probabilities $h_p/p$, so $\E\log d\le
2k\sum_p(\log p)/p\le0.021L$. Markov's inequality retains at least
half the product below $X^{0.24}$. As $|A_0|\ge c\sqrt X/2$, this
proves \eqref{kbound}. For $k=101$ the exponent is $100+2^{-101}>100$. Thus this bound
is $o(L^{-100})$, proving the assertion.
\end{proof}

\subsection*{A construction requiring 100 exceptions}

The following construction works
for all rational quadratics, irrespective of the sizes of their
coefficients. It also works for a single infinite set on an unbounded
sequence of scales.

\begin{prop}\label{sharp}
For all sufficiently large $X$ there is an $A\subseteq[X]$ satisfying
the residue condition at all odd primes, with
\[
 |A|\gg\frac{\sqrt X}{(\log X)^{99.5}},
\]
such that every rational quadratic misses at least $100$ of its
points. There is also an infinite $A\subseteq\N$ satisfying the
same residue condition, with
\[
 \limsup_{X\to\infty}
 \frac{|A\cap[X]|(\log X)^{100}}{\sqrt X}=\infty,
\]
for which exactly $100$ exceptions are necessary. Neither assertion
uses the zero-free input.
\end{prop}

\begin{proof}
Work before a fixed change of variables, with the exceptional set
\[
 \mathcal E=\{-i^2:1\le i\le99\}\cup\{2\}.
\]
We will adjoin a set of squares, including $1^2,\ldots,105^2$.
Put $P_0=20000$ and $M=\prod_{p\le P_0}p$. At the end apply
$x\mapsto M(10000+x)$. This makes all points positive, enforces
the residue condition at the small primes and is invertible at
every larger prime. Composing with its inverse preserves the
class of rational quadratics.

At $p>P_0$ let $s_p$ count the nonsquares from $\mathcal E$,
with multiplicity. There are no zero residues among these points.
If $s_p>0$, forbid the zero root class and $j_p=s_p-1$ distinct
nonzero pairs $\{\pm a\}$ of root classes. If $s_p=0$, set $j_p=0$
and forbid nothing. In choosing the pairs, always protect the
pairs represented by $1\le a\le\sqrt p$. There is ample room since
$(p-1)/2-\sqrt p>100$. These rules remove at least $s_p$ square
values when needed, so the combined set uses at most $(p+1)/2$
residues. The cost can be read off directly from the two symbols
$\chi_p(-1)$ and $\chi_p(2)$.
\[
\begin{array}{c|rrrr}
p\bmod8&1&3&5&7\\ \hline
s_p&0&100&1&99\\
2j_p&0&198&0&196
\end{array}
\]
In particular the mean of $2j_p$ in these classes is $98.5$.

Suppose choices have already been made through some fixed $Y\ge P_0$,
initially $Y=P_0$. For $T$ sufficiently large in terms of $Y$,
take candidate roots $n$ prime in $(T/2,T]$ with
\[
 n\equiv1\pmod{8\prod_{P_0<p\le Y}p}.
\]
There are $\gg_Y T/\log T$ such roots. They satisfy the old
restrictions, and they never encounter a forbidden zero, since at
$p=n$ one has $p\equiv1\bmod8$. For each new prime $Y<p\le T^2$
choose the $j_p$ least populated unprotected pairs among the
currently surviving roots. The proportion lost is at most
\[
 \frac{j_p}{(p-1)/2-\lfloor\sqrt p\rfloor}
 =\frac{2j_p}{p}+O(p^{-3/2}).
\]
The bound is less than $1/2$. By Mertens' theorem in the four
fixed progressions modulo $8$, the product of the retained
proportions is $\gg(\log T)^{-98.5}$. Every later prime protects
all these survivors automatically. Thus the construction gives
$\gg_Y T/(\log T)^{99.5}$ roots at this stage. The first 105 roots
are always protected.

For the finite assertion take $Y=P_0$ and
$T=\lfloor\sqrt{X/M-10000}\rfloor$. For the infinite assertion
keep the survivors of each stage, replace $Y$ by $T^2$ and repeat.
For each fixed $Y$ the factor $(\log T)^{1/2}$ eventually beats
any prescribed constant. We can therefore arrange that the ratio
in the statement at $X=M(10000+T^2)$ exceeds the stage number.

It remains to rule out a different quadratic. Undo the fixed
change of variables. A rational quadratic can be written as
$a(n+b)^2-t$ with $a,b,t\in\Q$, $a\ne0$. If it misses at most
99 points it covers at least six of the first 105 squares, say
$u_1^2,\ldots,u_6^2$. Consequently
\[
 \prod_{i=1}^6(t+u_i^2)\ \text{is a square in }\Q .
\]
For each of the finitely many choices, the associated smooth
projective curve has genus two. Faltings' theorem \cite{Faltings}
leaves a finite list of possible $t$, independent of $T$.
For each $t$ choose one of the six squares with $u_i^2+t\ne0$.
A further covered square $n^2$ requires
$(u_i^2+t)(n^2+t)$ to be a rational square. If $t\ne0$, at all
but finitely many primes this allows at most $(p+3)/2$ residues
for $n$, by the complete quadratic character sum. The ordinary
large sieve through $\sqrt T$, as in \eqref{miss}, gives only
$O(\sqrt T\log T)$ such $n\le T$, uniformly over the finite list.
This contradicts the counts just proved, also along the infinite
sequence. If $t=0$, one covered positive square forces $a$ to be
a rational square. All 100 members of $\mathcal E$ are then
missed. The map $n\mapsto n^2$ covers every other point before
the change of variables.
\end{proof}

\paragraph{The corresponding infinite conclusion.}
The particular question in \cite[Problem 47]{Problems} asks for
containment of the entire infinite set if its counting function is
not $O(\sqrt X/(\log X)^{100})$. Proposition~\ref{sharp} shows
why exceptions are necessary. We now show that the finite upper
bound of $100$ passes to a single polynomial for the infinite set.

Assume the zero-free input and suppose an infinite $A\subseteq\N$
satisfies the residue condition at all sufficiently large primes
and $|A\cap[X]|\ge c_0\sqrt X L^{-100}$ for arbitrarily large $X$,
with a fixed $c_0>0$. Multiplying $A$ by the product of the finitely
many exceptional odd primes makes the local hypothesis valid
everywhere, with a change of the constant. Apply the theorem, for
example with $B=101$, and the bound \eqref{kbound} for $101$ exceptions at the original
density up to a constant factor. Thus even though we have applied
the first part at exponent $101$, there are at most $100$
exceptions along an unbounded sequence of cutoffs. Among the first $106$ points there are
therefore six fixed distinct $a_i$ covered on a subsequence.
Put $t=J/m$. Then
\[
 v^2=\prod_{i=1}^6(t+a_i),\qquad v=(D/m)^3\prod_{i=1}^6 n_i .
\]
The smooth projective model has genus two. By Faltings' theorem \cite{Faltings}
there are only finitely many possible $t$. Pass to a fixed one,
hence to fixed $m,J$ by coprimality. One nonzero $ma_i+J$ fixes
$D$ as its signed squarefree part. This single quadratic misses
at most $100$ points of the entire set, as is seen by passing to
the unbounded subsequence. Divide its values by the initial
multiplier to return to the original set.

\subsection*{What a bounded exception count requires}

There is an elementary way to indicate the strength of the extra
analytic input. For signed squarefree $b\ne0,1$ put
\[
 S_b(y)=\sum_{\substack{2<p\le y\\\chi_p(b)=-1}}\frac1p .
\]
Fix any $B>0$. Given Theorem~\ref{thm:main}, a bound $O_B(1)$
on the number of exceptions in its range is equivalent to the
existence of a constant $\gamma>0$ such that
\begin{equation}\label{criterion}
 S_b(|b|)\ge\gamma\log\log |b|
 \qquad\text{for all sufficiently large }|b|.
\end{equation}
The necessity holds even if the competing quadratic has unrestricted
height. The criterion concerns boundedness only. It need not give
the optimal bound of $100$.

\paragraph{Necessity.}
Suppose $k-1$ exceptions always suffice for some fixed $k$.
Take $P$ to be the product of all primes through $10(k+5)^2$.
For a large $|b|$ put $X=4(kP)^2|b|$. Before translation by $X/2$,
take the $k$ points $b(Pi)^2$, $1\le i\le k$, and adjoin squares
$n^2$ with $1\le n\le\sqrt{X/2}$. The $k$ points reduce to zero
at primes dividing $P$. At every other odd prime $p\le\sqrt X$
with $\chi_p(b)=-1$, forbid the $k$ least populated nonzero pairs
of root classes among those avoiding $1,\dots,k+5$. This makes
room for all $k$ points and loses a proportion at most
$2k/p+O_k(p^{-2})$, bounded away from one. The retained count is
\[
 \gg_k\sqrt X\,\exp(-2kS_b(\sqrt X)).
\]
A competing quadratic missing at most $k-1$ points would cover
six of the first $k+5$ squares. The same finite-list argument
as in Proposition~\ref{sharp} forces $t=0$ whenever the retained
count exceeds $\sqrt X/L^B$, and then misses all $k$ extra points.
Consequently $S_b(\sqrt X)\ge (B/(2k))\ell-O_k(1)$.
Since $\sqrt X<|b|$ eventually, this proves \eqref{criterion}.

\paragraph{Sufficiency.}
Fix $k$ and put $Y=X^{1/(100k)}$. We claim
$S_b(Y)\ge\gamma_1\ell$ for all $|b|\le X^2$, $b$ as above,
with $\gamma_1>0$ independent of $k$ for $X$ sufficiently large
in terms of $k$. When $\log|b|\ge\sqrt L$, use \eqref{criterion}
and the $O_k(1)$ reciprocal mass between $Y$ and $X^2$.
Otherwise take the primitive quadratic character $\chi$ belonging
to $b$ and $\sigma=1+1/\log Y$. Periodicity of $\chi$ gives
$L(\sigma,\chi)\ll\log(3|b|)$ by summing a first period trivially
and using partial summation thereafter. By the Euler product,
\[
 \ell-2S_b(Y)-o(\ell)
 \le \log L(\sigma,\chi)\le \tfrac12\ell+O(1).
\]
Indeed replacing the prime terms by the sum through $Y$ with
weights $1/p$ costs $O(1)$ by partial summation and the prime
number theorem. Primes dividing $2b$ cost $O(\log\ell)$ by splitting
at $L$.

Now take the squarefree parts of $k$ exceptional values $D(mx_i+J)$.
Removing the prime divisors of \eqref{excluded} costs $o_k(\ell)$
by the same splitting argument. By \eqref{rootloss} we have
$\sum_{p\le Y} h_p/p\ge k\gamma_1\ell/2$ over the remaining primes.
The Euler product and first-moment truncation in the proof of
Proposition~\ref{prop:fixedk} imply $c\ll L^{-k\gamma_1/2}$.
Choose $k>2B/\gamma_1$ for a contradiction. This proves sufficiency.

\section{A further range by letting the depth grow}\label{sec:growing}

For any fixed $B$ the proof is complete. We now let the depth
grow with $X$. The estimates in Section~\ref{sec:bulk} were
formulated so that the same large sieve and frequency sum apply.
We check the dependence on the depth, since here an error of a
fixed inverse power of $L$ would be too large.

\begin{theorem}[Further proposed range]\label{stronger}
Put $\eta=10^{-4}$. The conclusions \eqref{main} and \eqref{logbad}
of Theorem~\ref{thm:main} still hold if we assume only
\[
  \exp\big(-(\log\log X)^{1+\eta}\big)\le c\le1
\]
for all sufficiently large $X$. With the extra zero-free input of
Section~\ref{sec:strip}, the exceptional set in this range has size
at most $1+\log(1/c)/\log\log X+o(1)$.
\end{theorem}

\paragraph{Parameters.}
Write $T=\ell^{1+\eta}$, $h=\log\ell$. We prove \eqref{target}
with $\delta=L^{-0.01}$. In \eqref{collision} truncate at
$\sqrt X \exp(-2T)$, obtaining a bound $O(T)$ for all
$|E|\ge(\delta/4)^3|A|$ by the same pair count. In particular,
if \eqref{target} fails, discarding discrepancies larger than
$\delta$ costs $O(TL^{-0.18})$ in reciprocal mass. Thus in
\eqref{flat} the maximum is at most $2\delta$. The large-modulus
lemma is unchanged because $|A|\ge X^{1/2-o(1)}$.

Replace the parameters of Sections~\ref{sec:lists}--\ref{sec:close}
by
\[
 \begin{gathered}
 k=\lfloor h/100\rfloor,\quad m=2\lceil T\rceil,\quad
 t=2\lceil m/(2k^2)\rceil,\quad D_0=\log(m/\ell),\\
 \Delta_0=12mD_0,\qquad \Delta_j=32r_jmD_0\quad(1\le j\le k).
 \end{gathered}
\]
Use \eqref{freq} unchanged. We have $D_0=\eta h+O(1)$,
$k\ell=o(m)$, $2^k\le\ell^{0.007}$ and
$\log V_l\le40\cdot 2^l mD_0$. All estimates below are for
sufficiently large $X$, with no uniformity in $\eta$ intended.

The log centre for the bulk still exists since
$(\ell^4mL^{0.998})^{-1}\gg L^{-2}$. Solving \eqref{targets}
backwards gives
\[
 w_j=2^{k-j}\big(J+O(ktL^{0.996}+mD_0)\big),\qquad
 G=L/2+O(2^k mL^{0.998}).
\]
Indeed the sum of all $D_i$ is $O(ktL^{0.996})$, and the
errors in solving for $w_j$ are bounded by the geometric sum of
the individual errors. The errors in the logarithms of $R,u,H$
in \eqref{R} and \eqref{balance} are $O(k),O(r_j),O(kr_j)$,
respectively, by counting group cutoffs. The frequency slack
$2^{j-1}\sqrt m$ covers these errors.

The lower bound \eqref{positive} is still at least $e^{-m}$.
For $b=m+kt+2k+2$ we have
\[
 b\log b-(m+kt)\log\ell=mD_0+O(m).
\]
Here $kt=O(m/k)$ and $D_0=O(k)$. The cell densities cost
$\exp(O(k\ell))$, and the spectator normalizations beyond
$\ell^{-kt}$ cost $\exp(O(kt\log(2k)))$. Thus the repeated lists
cost at most $\exp(-5mD_0+O(m))$. This gives \eqref{eta0}.

\paragraph{Uniform comparison estimates.}
For $r=2^l$, we will prove the following bounds for the two left
sides in Lemma~\ref{comparison}, with the same optional multiplier
in the second.
\begin{align}
 \text{Norm bound}&\ \le\exp(r\Delta_0+O(rm)),\label{uniformnorm}\\
 \text{Unmatched bound}&\ \le\exp(-\ell^{1.5}).\label{uniformsigned}
\end{align}
We record the sizes needed to justify the errors first.
There are $O(rm)$ current slots and $O(kr)$ internal compensation
positions. The logarithm of the number of permutations, equality
patterns and frequency assignments combined is
\[
 O(rm\log(rm)+kr\log(2kr)+r\log V_k)\le\ell^{1.05}.
\]
In particular $\log Q_f\le\ell^{1.05}$. The compensation domination
in Section~\ref{sec:support} costs $\exp(O(kr\ell))$, with the
equality patterns above counted separately. The logarithm of
the bound \eqref{sup} is $O(krt L^{0.996})=o(L^{0.997})$.
The logarithm of the product of all small entries, counting
internal ones with multiplicity, is $O(kr2^k mL^{0.998})=o(L^{0.999})$, allowing for the
largest compensation centre in \eqref{targets}.
Thus the errors from \eqref{mix}, second-order lifts, active
bulk primes, polynomial tests and coincidences are all
$O(\exp(-\ell^2))$ even after summation. In the polynomial tests
one can bound degrees by $O(krm)$ by adding
the degrees along the paths in \eqref{split}.

The real weight is bounded by $\exp(-r\Delta_0+O(kr))$.
For the signed estimate we also need a derivative bound. Each
substitution on its support has normalized coefficients of size
$\le V_{j-1}\exp(\Delta_j+O(kr_j))$. Their derivatives in
logarithmic coordinates cost at most a factor $O(rm)$. At most
$k$ substitutions occur along any path, and all other cutoffs
have bounded first derivatives in their arguments. This gives
$\exp(O(k\log V_k+k^2r+krm))\le \exp(\ell^{1.1})$
as a bound for first derivatives of the smooth product, by the
same argument as in Section~\ref{sec:support}.

\paragraph{The norm estimate.}
We have $\log(D_*Q_f)=o(L^{0.997})$, so \eqref{bulkdom}
applies unchanged. The logarithm of the cost $K_0$ in
\eqref{onefree} is $O(r\ell+ltr)=O(rm)$. The error in the
exponent of \eqref{totfreq} is $O(r\sqrt m+r\log\ell)=o(rm)$.
Combining this with \eqref{smooth}, the compensation domination
and the count of equality patterns gives the log bound
\[
 2r\Delta_0-r\Delta_0+O(rm+kr\ell+kr\log(2kr))
 =r\Delta_0+O(rm),
\]
which is \eqref{uniformnorm}. There is no separate cost for
counting the frequency assignments here, since \eqref{totfreq}
already sums over them.

\paragraph{The unmatched estimate.}
In the proof of \eqref{largesieveextension} we still have
$C n_D k/\ell\le \exp(o(L^{0.2}))$ and $D_*Q_f\le Z_0^{1/3}$.
Thus \eqref{sloterror} applies with $B_W\le\exp(\ell^{1.1})$.
Even after the summations above the error is at most
$\exp(-\ell^{1.8})$. By \eqref{fourth} and the bound $2\delta$
in \eqref{flat} we may take $\epsilon_X\ll L^{-0.01}$.
The logarithm of the bound from \eqref{unmatchedmain}, including
all choices of frequencies and the outer factors, is at most
\[
 -0.01\ell t+O(ltr+t)+O(\ell^{1.1})\le-2\ell^{1.5},
\]
since $t\ge m/k^2$ and $r\le\ell^{0.007}$. This gives
\eqref{uniformsigned}.

\paragraph{Closing the iteration.}
At the diagonal of step $j$, write $r=r_j$. The matched bulk
permutations including their priors cost
$\exp(rmD_0+O(rm))$. The spectator permutations and priors cost
$\exp(O(rm))$ since $n_s=O(rm/k)$ and
$\log(Ckn_s/\ell)\le D_0+\log r+O(1)=O(k)$ when $n_s>0$.
The remaining permutations cost at most $((2r)!)^k$, with cell
densities costing $\exp(O(kr\ell))$. Thus the matched part is
at most
\[
 \exp(-\Delta_j+r\Delta_0+rmD_0+O(rm))
 =\exp(-19rmD_0+O(rm)).
\]
The unmatched part costs at most $\exp(-\ell^{1.5}+O(\ell^{1.1}))$.
Hence the propagation in Section~\ref{sec:close} is unchanged.
For the last permutation average put $r=2^k$. By \eqref{uniformnorm},
the log of the matched bound for $|\eta_k|^2$, divided by $rm$,
is at most
\[
 -k\log2+44D_0+O(1)\ \longrightarrow\ -\infty ,
\]
using $\log V_k=(32r-20)mD_0+r\sqrt m$ and
$44\cdot10^{-4}<0.01\log2$.
By \eqref{uniformsigned} the unmatched part is again negligible.
This contradicts propagation and proves the required local estimate.

\paragraph{The global argument with a varying bias.}
Return to the notation of Section~\ref{sec:mom}.
In the choice of $R,P,Z$ the conditional collision estimate now
excludes $O(T\delta^{-2})=o(L^{0.1})$ cells at each step.
Whenever a mean of functions bounded by one is at least
$\delta/2$, the set where the function is at least $\delta/4$
has relative size at least $\delta/4$. Thus the three restrictions
retain at least $(\delta/4)^3|A|$ points, as required for the
collision estimate. The log loss in \eqref{moment} is at most
\[
 T+(2k+5)\log(4/\delta)+o(1)=o(r)
\]
by \eqref{scalesglobal}. The estimates of the moment and the
rational approximation are otherwise unchanged. In the final
amplifier $\delta N=R^{1-o(1)}\gg L/\log R$, and
$2a_0\log(1/\delta)=O(a_0\log L)$. Thus the bound on the number
of square classes and \eqref{goal} follow as before. Sections
\ref{sec:burgess}--\ref{sec:shape} use only $1/c\le e^T=X^{o(1)}$,
and for the estimate after \eqref{frequency} we have
$\log\mathcal H=O(T)=o(\sqrt L)$ by the height bound. This proves the first part of
Theorem~\ref{stronger}.

\paragraph{Counting exceptions with the extra input.}
In Section~\ref{sec:strip} allow $1\le k\le \lceil2\ell^\eta\rceil$.
The conductors of the characters there have $\log q=O(kL)$.
On $L^{100}<p\le X^{1/(100k)}$ the reciprocal sum for a nonsquare
product is $O(k^2 L^{-17/4})$ before excluding the primes in
\eqref{excluded} and the divisors of that product. Indeed the bound
for $\sum_{n\le t}\Lambda(n)\chi(n)$ gives
$O((kL)^2(L^{100})^{-1/16})$ by partial summation.
The discarded primes have reciprocal mass $O(k^2L^{-99})$.
The sum of the absolute coefficients in the expansion of $h_p$
is $O(k)$, and the remaining prime mass is
$\ell-\log\ell-\log k+O(1)$. The logarithmic first moment cutting
off the Euler product is still at most $0.021L$, uniformly.
Accordingly $k$ exceptions imply
\[
 \log(1/c)\ge
 (k-1+2^{-k})(\ell-\log\ell-\log k-O(1))-O(1).
\]
Taking $k=\lceil2\ell^\eta\rceil$ first rules out that many
exceptions. Taking $k$ equal to their actual number when positive
then gives the asserted bound, since
$\ell^\eta\log\ell=o(\ell)$.
\hfill$\square$


\begin{thebibliography}{10}
\bibitem{Faltings} G. Faltings, \emph{Endlichkeitss\"atze f\"ur abelsche
Variet\"aten \"uber Zahlk\"orpern}, Invent. Math. 73 (1983), 349--366.
\bibitem{Problems} B. Green, \emph{100 open problems},
\href{https://people.maths.ox.ac.uk/greenbj/papers/open-problems.pdf}{Problem 47}.
\bibitem{GH} B. Green and A. J. Harper,
\emph{Inverse questions for the large sieve},
\href{https://arxiv.org/abs/1311.6176}{arXiv:1311.6176},
Proposition 3.5.
\bibitem{HB} D. R. Heath-Brown,
\emph{Burgess's bounds for character sums},
\href{https://arxiv.org/abs/1203.5219}{arXiv:1203.5219}.
\bibitem{OAI} OpenAI, \href{https://github.com/openai/math/tree/main/preprints/the-additive-indecomposability-of-the-primes-September-24-2026}{\emph{The additive indecomposability of the primes}},
24 September 2026, Sections 7--9.
\bibitem{QRH} OpenAI,
\href{https://github.com/openai/math/tree/main/preprints/The-Quasi-Riemann-Hypothesis-September-30-2026}{\emph{The Quasi-Riemann Hypothesis: A Zero-Free Half-Plane
$\Re s>7/8$}}, 30 September 2026. 


\end{thebibliography}
\end{document}